\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{
  hidelinks,
  pdftitle={Equivalence of Field-Weighted Reversal-Bounded Multi-Counter Automata},
  pdfauthor={Qian Peng and Peiwei Wu}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\CT}{CT}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\lcm}{lcm}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\src}{\mathrm{src}}
\newcommand{\snk}{\mathrm{snk}}
\newcommand{\Nrat}{N_{\mathrm{rat}}}
\newcommand{\Nzero}{N_{0}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert_1}
\newcommand{\rev}{\mathrm{rev}}
\title{Equivalence of Field-Weighted\\
Reversal-Bounded Multi-Counter Automata}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 31, 2026}

\begin{document}
\maketitle

\begin{abstract}
For a fixed number of counters and a fixed reversal bound, equivalence
of one-way multi-counter automata with binary rational or explicit
finite-field weights is in \(\mathsf{PSPACE}\). Finite-field equivalence
is in \(\mathsf{coRP}\) when the characteristic is fixed or given in
unary. For any fixed ambiguity bound, language equivalence and
inclusion also lie in \(\mathsf{coRP}\). In each case a shortest
counterexample has at most singly exponential length. We allow zero
tests and silent moves, assuming finitely many successful paths per
word before cancellation.

Summing by length can hide discrepancies between anagrams.
We encode counter histories by integer balances and show that distinct
equal-length factors of a lexicographically first witness yield
linearly independent matrix products. For fixed counter and reversal
bounds, this independence and a matrix identity give generic matrices
of polynomial size that detect every length at which the machines
differ. In positive characteristic, digit sections test all lengths
for a single substitution of the matrix entries.

With any supplied reversal bound, equivalence is decidable over
every effective field of specified characteristic, with elementary
witness bounds independent of the weights. Adapting Howell and Rosier's
construction gives \(\mathsf{PSPACE}\)-hardness for deterministic
real-time unary two-counter machines with binary reversal budgets.
We also give exponential witness bounds over arbitrary fields for
stacks with a common visible alphabet, linear grammars and unmarked
one-turn stacks.
\end{abstract}

\section{Introduction}\label{sec:intro}

Suppose the weights assigned by two machines differ by \(1\) on
\(ab\), by \(-1\) on \(ba\), and nowhere else. Summing over all words
of each length gives the same answer for both machines. Even if we
mark each letter by a separate commuting variable, the two words
contribute to the same monomial and the differences cancel. Assigning
the matrix units \(E_{12}\) to \(a\) and \(E_{21}\) to \(b\) separates
the two contributions over every field, since
\[
       E_{12}E_{21}-E_{21}E_{12}=E_{11}-E_{22}\ne 0 .
\]
In this example matrices of size two suffice. Can we choose a
matrix size from the machines alone that detects a discrepancy at
\emph{every} length at which one occurs?

For reversal-bounded counters we can. The size is polynomial when
the number of counters and the reversal bound are fixed.

The same cancellation can hide a failure of language inclusion.
Consider two unambiguous acceptors for which the only words in the
first language but outside the second are \(ab\) and \(ba\).
Counting these words in the field of two elements gives zero.
By retaining the order of the letters we can use this very field
to decide inclusion in randomized polynomial time. For any fixed
bound on the number of accepting paths per word, we can use a
fixed prime larger than the bound.

\subsection{Machines and equivalence}

A one-way machine over a finite alphabet \(\Sigma\) and a field \(\F\)
has finite control and \(c\) nonnegative integer counters, initially
zero. Each edge carries a weight in \(\F\), tests any subset of the
counters for zero or positivity, reads one letter or \(\eps\), and adds
a vector in \(\{-1,0,1\}^c\). The tests use the values before the update,
and an update that would make any counter negative is disabled.
Reading a letter moves the input head one position to the right.
Parallel edges are distinct choices. Initial weights depend on the
state, while final weights may also depend on the zero pattern.

We discard choices of weight zero. A successful path consumes the
whole word and uses an initial and a final choice. Its weight is
the product of the initial, edge and final weights. We assume
\emph{finite success}, meaning that each word has finitely many
successful finite paths before cancellation. This holds automatically
in real time and for unambiguous acceptors. The weight of a word
\(w\) is then the finite sum of the weights of its successful paths.
Two machines are equivalent if they define the same function
\(\Sigma^*\to\F\), which we call a word series.

A reversal of one counter is a sign change in its sequence of nonzero
updates. We are given \(k\geq 0\) such that every successful path makes
at most \(k\) reversals in each counter. Alternatively one may enforce
this bound as part of acceptance. The reversals need not occur at
the same times on different counters or on different paths.

To compare two machines we pad them with idle counters as needed,
take their disjoint union and negate the initial weights of the
second machine. The resulting series \(f\) is their \emph{discrepancy}.
We use the larger of the two promised bounds and retain any separately
enforced restrictions. A \emph{witness} is a word \(w\) with \(f(w)\ne 0\).

\begin{theorem}[Counter equivalence]\label{thm:counters}
With a supplied reversal bound \(k\) and finite success, equivalence
is decidable over every effective field of specified characteristic.
For any number \(c\) of counters there is an explicit elementary
witness bound independent of the weights, with the characteristic
included in the parameters.

For fixed \(c,k\), the following hold in the unit-update model of
input bit length \(N\).
\begin{enumerate}
\item Over binary rationals and explicitly given finite fields,
equivalence is in \(\mathsf{PSPACE}\). The same holds for explicit
finite extensions of \(\Q\). A witness, if one exists, has length
at most \(2^{\operatorname{poly}(N)}\).
\item In characteristic \(p>0\) the length bound holds over any
field, with \(\log p\) counted in \(N\). Over explicit finite fields
equivalence is in \(\mathsf{coRP}\) for fixed or unary \(p\).
\item For each fixed bound on the number of accepting paths per
word, language equivalence and inclusion are in \(\mathsf{coRP}\),
with singly exponential witnesses to failure.
\end{enumerate}
If \(k\) is instead part of the input in binary, equivalence is
\(\mathsf{PSPACE}\)-hard over every field even for deterministic
real-time unary machines with two counters and unit weights.
\end{theorem}

An effective field provides algorithms for arithmetic and equality
on represented elements. The bit bounds require more information.
For a finite extension we are given a basis and a multiplication
table over the prime field, as detailed in Section~\ref{sec:decision}.
All algorithms assume the stated promises. An integral update can
be split into private unit steps that move each coordinate
monotonically. The entire sequence uses one input action, one test
of the old values and one application of the edge weight. The
input size counts this expansion.

The hardness reduction allows the reversal bound to grow with the
input and gives no hardness result for fixed \(c,k\).
Corollary~\ref{cor:parameters} extends the
bit bounds to explicit finite extensions of rational function fields,
with the parameters given as part of the input.

\subsection{Detecting words before counting lengths}

For each letter \(a\) let \(G_a\) be a matrix of independent
indeterminates and write \(G_w\) for the ordered product along \(w\).
The main step in Theorem~\ref{thm:counters} is to find a single
matrix size \(D\) for which, simultaneously for all \(n\ge 0\),
\[
  \sum_{|w|=n} f(w)G_w=0
  \quad\Longleftrightarrow\quad
  f(w)=0\ \text{for every }w\in\Sigma^n .
\]

A zero test depends on the order of the preceding counter updates.
The reversal bound lets us check all such tests using commuting
variables. In Section~\ref{sec:balances} we assign a common integer
balance to each increasing phase and the decreasing phase that
follows it. When the counter begins to increase again, we transfer
the remaining height to the next balance. Requiring every balance
to vanish at the end forces these transfers uniquely and validates
the intermediate zero tests. Finite success bounds the number of
silent moves linearly in the word length. We can thus recover
\(f(w)\) from a product of \(P\times P\) matrices in commuting
variables by a linear functional depending only on \(|w|\).

In characteristic zero the same matrix size suffices to record the
order of the letters. A rational basis of the coefficient rows of
the generic products has a nonsingular Gram matrix. In positive
characteristic its determinant can vanish.

To obtain a test over any field, we study the lexicographically
first witness at a given length (Section~\ref{sec:detectors}).
A linear dependence among the products for its distinct equal-length
factors would express its discrepancy in terms of discrepancies of
earlier words, all zero. Once we clear denominators, counting the
available monomials bounds the number of distinct factors of a
chosen length. A matrix identity also limits how many disjoint
factors of that length can occur in strictly decreasing order.
Together these bounds let us write the witness as short strings
interspersed with powers of short words. A cycle records a period
once, however often it repeats.

We next sum the matrix tests over all lengths. Each entry of the
resulting series is a constant term of a rational function
(Section~\ref{sec:rational-function}). In positive characteristic we
can read the index one digit at a time while keeping the numerator
in a fixed finite-dimensional space (Section~\ref{sec:positive}).
For small primes we can compute the span of the resulting
numerators in polynomial time after a random matrix substitution
(Section~\ref{sec:random}). If the input is restricted to a product
of a fixed number of starred words, we can mark the exponents
directly and obtain a deterministic test for the same range of
primes (Corollary~\ref{cor:bounded}).

Over \(\Q\), a differential equation forces the first nonzero index
to be a root of an integer polynomial. A bound on its coefficients
gives the length estimate used in the polynomial-space algorithm
(Sections~\ref{sec:rational} and~\ref{sec:space}). To obtain a bound
independent of the weights in characteristic zero, we let the weights
vary. Section~\ref{sec:uniform} shows why the indicial roots stay
constant and how to proceed when the indicial polynomial vanishes
upon specialization. In Table~\ref{tab:lengths} only the first
counter bound depends on the heights of the weights. The other two
use the graph and the characteristic alone. The last two rows give
the corresponding bounds for stacks.

\begin{table}[tb]
\centering
\small
\caption{Upper bounds on shortest witnesses. Here \(s\) counts
normalized states, \(d_*\)
counts pairs in the same top group, and \(r\) counts normalized
grammar variables. The \(F_j\) are Fibonacci numbers.}\label{tab:lengths}
\begin{tabular}{@{}lll@{}}
\toprule
Model & Witness length & Reference\\
\midrule
Counters over \(\Q\) & \(\le L!\,V^L\) & \eqref{eq:rational}\\
Counters in characteristic zero & \(\le W!\,(3\cdot 2^E)^W\) & \eqref{eq:uniform}\\
Counters in characteristic \(p>0\) & \(<p^{b-1}\) & \eqref{eq:positive}\\
\midrule
Common visible alphabet & \(\le (s-1)2^{d_*-1}\) & Theorem~\ref{thm:visible}\\
Linear grammar or one-turn stack & \(\le r F_{2r+1}\) & Theorem~\ref{thm:linear}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Relation to earlier work}

Unit weights on unambiguous machines give characteristic functions.
Bostan, Carayol, Koechlin and
Nicaud~\cite[Proposition~13, Theorem~23 and Corollary~24]{bckn}
identify the languages of unambiguous two-way reversal-bounded counter
machines (with reversal-bounded input head as
in~\cite[Proposition~13]{bckn}) with those of weakly unambiguous Parikh
automata. They
compare the word counts at each length for the first language and
for its intersection with the second. Both counting series are
holonomic. For the Parikh
automata their non-inclusion bound is \(2^{2^{O(d^2\log(dM))}}\),
where \(d\) is the sum of the dimensions and \(M\) is the product
of the two structural sizes and the two maximum coordinate values,
including the semilinear presentations. Structural size counts states,
transitions, linear components and their periods. The coordinate
maximum includes updates, bases and periods. For fixed positive \(d\)
and positive coordinate bounds, the length estimate is singly
exponential in a polynomial in \(M\). Their time bound has the same
form.

To transfer a complexity bound between the two models one also needs
to control the size of the translation. We decide inclusion directly
for one-way machines with fixed counter and reversal bounds. The
simulation from Parikh automata to counter machines preserves
the number of accepting runs when the final constraint has an
unambiguous presentation. This gives the same \(\mathsf{coRP}\)
inclusion test for their Parikh model at fixed dimension with unary
entries (Corollary~\ref{cor:parikh}).
Baumann et al.~\cite[MR3]{bgkmpz} give a language-preserving logspace
translation from reversal-bounded counter automata to integer vector
addition systems with states.

The distinction between a fixed reversal bound and a binary input
bound already arises for deterministic machines. For binary bounds
Howell and Rosier~\cite[Theorem~6
and Section~3.3]{hr} proved \(\mathsf{PSPACE}\)-hardness of deterministic
two-counter nonemptiness and discussed the transfer to equivalence.
Their Corollary~5 gives \(\mathsf{NEXPTIME}\)-complete nonemptiness
for deterministic machines with three counters. In their simulation
the input supplies the nondeterministic choices. We can also label
every forced step by its transition name. The resulting word then
specifies a unique computation, so unit weights make equivalence
to zero \(\mathsf{coNEXPTIME}\)-hard over every field with three
counters and a binary budget. Section~\ref{sec:hard}
gives the two-counter simulation on a unary clock and bounds the
number of bits needed for the counter values.

In the opening example, grouping \(ab\) and \(ba\) by length hid
their discrepancies. Cancellation can occur even earlier. Two paths
of weights \(1\) and \(-1\) reading the same word in one machine
cancel. A translation that preserves acceptance alone can lose this
cancellation.
Over \(\Q\), even series with the same support may assign different
nonzero weights to a word.
Since Theorem~\ref{thm:counters} compares the sum for each word,
the construction in Section~\ref{sec:balances} preserves individual
paths and their weights. Once we have bounded the silent steps, a
signed encoding of pairs of paths lets us recover a rational witness
estimate from the holonomic count bounds of~\cite{bckn}
(Section~\ref{sec:space}). This argument uses a sum of squares over
\(\Q\). In characteristic two even two unit squares cancel.

Worrell~\cite{worrell} uses matrix substitutions to test multitape
multiplicity automata. In our setting we must also extract the
balances from the product, although their partial sums can be
unbounded. The use of ordered factors in polynomial identities
goes back to Shirshov's height theorem. Belov and Kharitonov
give quantitative estimates~\cite{height}.
Here the Laurent support of the matrices gives a further bound on
the number of distinct factors. For sections of rational series in
positive characteristic see Adamczewski and Bell~\cite{ab}.

For a single counter over an effective field, finite success suffices
for decidability even without a reversal bound~\cite{pwone}.
Appendix~\ref{app:contexts}
explains why the argument using a common space of suffix functions
fails for two counters.

Kiefer et al.~\cite[Theorem~5.3]{kmoww} compare distributions of
accumulated rewards by comparing their rational generating functions.
Here we need only the zero-balance coefficient, which is the same
for \(x\) and \(x^2\), for example.
Requiring equality of the rational functions would therefore be
too strong.

For visible stacks, Kiefer et al.~\cite[Proposition~6.2]{kmoww}
use the span of matrices of well-matched words over \(\Q\).
Section~\ref{sec:visible} extends this argument to arbitrary fields
and accounts for unmatched calls and returns. For linear grammars,
Harju and Karhum\"aki~\cite{hk} reduce multiplicity equivalence to
two-tape equivalence when a symbol marks the middle. Balaji,
Clemente, Nosan, Shirmohammadi and Worrell~\cite[Section~V]{bcnsw}
recall this reduction and study multiplicity equivalence on bounded
languages.

For unmarked linear grammars we obtain a singly exponential witness
bound over any field. It applies even when two one-turn machines
turn at different positions on the same word
(Section~\ref{sec:linear}). The elimination argument of
Spacedust9016~\cite{linear} decides unambiguous equivalence by
comparing parse counts modulo two. The recurrence
\(B(n+1,m)=B(n,m^3)+1+m\) in those notes tracks lists of residuals.
We bound the dimensions of two spaces instead, one for the derivative
equations and one for the tests. A pivot changes the bounds from
\((A,B)\) to at most \((A+B,A+2B)\).

Our companion paper~\cite{pwstack} decides equivalence for every
supplied finite bound on height reversals, without a comparable
length estimate. Neither argument covers general unambiguous
context-free grammars. Makarov~\cite[Section~4]{makarov}
explains why a fixed matrix size can fail to distinguish two
languages even when we compare their series one length at a time.

Section~\ref{sec:checks} illustrates the constructions on finite
examples. The undecidability result for an unspecified bound on
successful paths in Section~\ref{sec:implicit} uses two-counter
machine halting~\cite{dudenhefner}.

\section{\texorpdfstring{F\kern0.04em r}{Fr}om counter histories to integer balances}\label{sec:balances}

A counter can carry an arbitrarily large value across a reversal.
How can a finite graph check a zero test made later in the run?
Consider a counter starting at zero with updates
\[
             +1,\ +1,\ -1 \qquad\big|\qquad +1,\ -1,\ -1 .
\]
At the bar the counter still holds one unit. If we keep a separate
balance on each side, the transfer \((-1,1)\) cancels the two net
changes \((1,-1)\). No other transfer does so. This uniqueness lets
the graph guess the height at the bar and check the guess at the end
of the path. Monotonicity on either side of each reversal will also
let us check every intervening zero test.

A \emph{balanced path} in a finite directed graph runs from a designated
source to a designated sink and has total label zero in \(\Z^m\).
There is no test on a partial sum. Edges also carry input labels and
weights. The graph for the discrepancy machine has
\[
     m=c\bigl(1+\lfloor k/2\rfloor\bigr)
\]
coordinates. Write \(P\) for its number of vertices, including the
distinct source and sink. Each coordinate of an edge label has absolute value
at most one.

\subsection{Recording the changes of direction}

For each counter the finite control records a flag, zero or positive,
and the number \(r\) of reversals so far. Initially \(r=0\) and the
direction is up, since the first nonzero update must be an increment.
The control checks all tests against the old flags before updating
any of them. A zero update preserves both flag and direction. An
increment sets the flag to positive. A decrement requires a positive
flag and guesses either flag afterwards. Each change of direction
increases the corresponding \(r\), and an edge exceeding the reversal
budget is disabled.

Each counter starts in the first of \(1+\lfloor k/2\rfloor\)
coordinates, called slots.
A nonzero update contributes to slot \(1+\lfloor r/2\rfloor\), using
the count \emph{after} any change of direction. A slot thus records an
increasing part followed by a decreasing part, either possibly empty.
At a change of slot, just before the new increment, the graph guesses the
current height \(h\) and transfers \(h\) units from the old slot to
the new one. Each unit subtracts one from the old coordinate and adds
one to the new coordinate. After the final test the graph transfers
the remaining height out of the last slot, with no receiving slot.
Every transfer, including this last one, requires \(h=0\) for a zero
flag and \(h\ge 1\) for a positive flag. All unused slots stay at zero.

To count each original path once, we need a unique way to realize
each transfer. The graph uses a bypass for a zero transfer and, for a
positive transfer, a mandatory unit edge, a unit loop traversed
\(h-1\) times and a single exit. All these edges are silent and
have weight one. Private states remember the pending original edge
and all flag choices. Simultaneous transfers occur in counter order,
followed by the original update with its input and weight exactly
once. Private edges from the source and to the sink encode the
initial and final choices.
There are at most \((2(k+1))^c\) records at each original state and at
most \(2^c\) choices of new flags for each record and edge. Each choice
requires \(O(c+1)\) private states. In particular \(P\) can be counted
directly and is polynomial in the explicit description and \(k\) for
fixed \(c\).

\begin{lemma}[Path correspondence]\label{lem:paths}
Successful paths and balanced paths are in bijection, preserving both
input words and weights.
\end{lemma}
\begin{proof}
A successful run supplies every flag and every transfer height.
Balance in each slot is precisely the conservation law
\[
   \text{incoming height}+\text{increments}-\text{decrements}
        =\text{outgoing height}.
\]
The run satisfies these equations, so its image is balanced.

Conversely, on a balanced path these equations determine the outgoing
heights successively from the initial height zero. During an
increasing part the recorded flags follow from the
incoming height and the increments. During a decreasing part the final
height is nonnegative. At every position with a decrement still to
come the height is strictly positive. A guessed zero at such a position
would prevent that decrement, since stays preserve the flag. After the
last decrement the outgoing transfer checks the flag, including when
there are intervening stays. This also handles a part with no decrement.
All intermediate tests are consequently valid, independently for each
counter. The fixed transfer order and private paths leave no further
choice once the run is specified.
\end{proof}

\subsection{A uniform bound on the silent steps}

The transfer loops illustrate why we cannot simply rule out silent
cycles. What finite success excludes on a balanced path is a
nonempty collection of available silent cycles with zero total
displacement. Repeating such a collection would give infinitely many
successful paths for the same word. This restriction already bounds
the number of silent steps linearly in the word length.

\begin{lemma}[Silent steps]\label{lem:silent}
Every balanced path reading a word of length \(n\) satisfies
\begin{equation}\label{eq:silent}
  \#\{\text{silent steps}\}\le C(n+1),
  \qquad C=P\bigl(1+m\,m!\,P^m\bigr)-1.
\end{equation}
\end{lemma}
\begin{proof}
The \(n\) letters split the path into \(n+1\) silent stretches,
including possibly empty ones. We erase simple cycles successively
from these stretches.
At most \((P-1)(n+1)+n\) edges remain, including the \(n\) letter
edges. Each erased cycle has length at most \(P\), so its displacement
has maximum norm at most \(P\). Their total displacement \(b\) is the
negative of the displacement left behind. Hence
\(\lVert b\rVert_\infty\le P(n+1)\).

Let the columns of a matrix \(U\) be the distinct displacements of the
erased cycles, each represented by one such cycle. There is no
nonzero rational vector \(z\ge0\) with \(Uz=0\). Otherwise clearing
denominators would give a nonempty collection of cycles that we could
insert any number of times into the original path. Even a cycle
exposed by earlier erasures is a closed walk based at a vertex of
the original path. Insertions preserve all
subsequent edges since the graph never tests partial sums. This would
give infinitely many balanced paths for the same word, contrary to
Lemma~\ref{lem:paths} and finite success.

It suffices to bound the total multiplicity on an independent set of
columns. Indeed, initially \(U\lambda=b\) with \(\lambda\) the cycle
multiplicities. If the columns in its support are dependent, there is
a nonzero rational dependence \(z\) on them with \(\sum_j z_j\ge0\),
after changing its sign if necessary. It has both signs. Increasing
\(\tau\) from zero until a component in the support of
\(\lambda\) first vanishes in \(\lambda+\tau z\) shrinks the support and preserves
nonnegativity without decreasing the total multiplicity. Iteration
leaves \(j\le m\) independent columns. The remaining multiplicities
may be rational, but their sum bounds the original number of erased
cycles from above. On a nonsingular \(j\)-row minor, Cramer's rule
bounds each remaining multiplicity by
\(j!P^j(n+1)\). The denominator is a nonzero integer and exactly one
numerator column is replaced by \(b\). An empty support needs no
estimate. In particular, when \(m=0\) there are no erased cycles.
The remaining silent steps cost at most \((P-1)(n+1)\), and the
erased cycles cost at most \(P m\,m!P^m(n+1)\) steps in all.
\end{proof}

\section{Detecting a discrepancy at a fixed length}\label{sec:detectors}

The balance condition depends only on the sum of the edge labels,
so we can record it with commuting variables. The opening example
shows what goes wrong if we do the same for the letters of the input.
To distinguish \(ab\) from \(ba\) we use two matrix products. The
first computes the weight of a given word. The second lets us test
all words of that length for a nonzero weight.

Let \(x=(x_1,\ldots,x_m)\) be commuting Laurent variables and write
\(x^v=\prod_i x_i^{v_i}\). An edge of weight \(\omega\) and displacement
\(v\) contributes the monomial \(\omega x^v\) to the corresponding
matrix entry, where we sum over parallel edges. Write \(E_0\) for
the silent matrix and \(A_a\) for the matrix of \(a\)-edges. We mark
silent steps by \(y\) and work with power series in this variable
whose coefficients are Laurent polynomials. Put
\[
           S=(I-yE_0)^{-1},\qquad T_a=A_aS .
\]
For a word \(w=a_1\cdots a_n\), let \(T_w=T_{a_1}\cdots T_{a_n}\)
and \(T_\eps=I\). The notation \(\CT\) selects exponent zero in
every subscripted variable. Then
\begin{equation}\label{eq:word}
 f(w)=\CT_{x,y}\left[
       \frac{y^{-C(n+1)}}{1-y}\,
       e_{\src}^{\mathsf T}S T_w e_{\snk}\right].
\end{equation}
Indeed each path has a unique leading silent stretch and one after each
letter. The \(x\)-constant term imposes balance. The factor \(1/(1-y)\)
provides a unique padding for each silent count up to \(C(n+1)\).
Lemma~\ref{lem:silent} shows that no contributing path is discarded,
even when the final sum is zero.

The \(\F\)-linear functional on \(T_w\) in~\eqref{eq:word} depends
only on \(n\). Thus an \(\F\)-linear relation among products for
equal-length words gives the same relation among their discrepancies,
even after we adjoin a common prefix and suffix.
We will use this observation to replace a factor of a witness while
leaving its surroundings fixed.

The matrices form a free module of rank \(P^2\) over a commutative
ring. One might try to work directly over \(\F\) by taking suffix
functions modulo a common subspace. Appendix~\ref{app:contexts}
shows why this yields a useful dimension bound for one counter
and why it fails already for two.

For each letter \(a\) let \(G_a\) be a \(D\times D\) matrix whose
entries, across all letters, are independent commuting indeterminates.
The ordered product \(G_w\), with \(G_\eps=I\), defines the series
\[
        F(t)=\sum_{w\in\Sigma^*} f(w)t^{|w|}G_w .
\]
We call this family of matrices a \emph{detector} if, for
every \(n\), the vanishing of \([t^n]F(t)\) implies the vanishing
of \(f\) on \(\Sigma^n\). The converse is immediate. The next two
constructions choose \(D\) independently of \(n\).

\subsection{A smaller matrix in characteristic zero}

\begin{lemma}\label{lem:gram}
In characteristic zero \(D=P\) suffices.
\end{lemma}
\begin{proof}
At length \(n\) the same integer matrix describes both the possible
discrepancies and the test for their vanishing. Its columns are indexed
by \(w\in\Sigma^n\). For each entry of \(G_w\) and each monomial in
the detector indeterminates, the corresponding row lists the integer
coefficients of that monomial in that entry as \(w\) varies.

The discrepancy vector \(v=(f(w))_{w\in\Sigma^n}\) lies in the
\(\F\)-span of the rows. Indeed, substituting \(T_a\) for \(G_a\)
in the monomial expansion is possible when \(D=P\). Applying the
endpoints and the linear operation in~\eqref{eq:word} then gives one
scalar per row, common to all its columns. This includes \(n=0\).

If \([t^n]F=0\), then \(v\) is orthogonal to every row. A basis chosen
over \(\Q\) has a positive definite Gram matrix over \(\Q\). Its
nonzero determinant remains nonzero in \(\F\), and the same rows still
span. Hence \(v=0\). The positivity argument concerns only rational
rows, so it imposes no order on \(\F\).
\end{proof}

In characteristic two the row space can meet its orthogonal
complement nontrivially. For example, with scalar letter weights
\(x\) and \(x^{-1}\) followed by \(\CT_x\), both mixed words of length
two have value one. A generic scalar substitution therefore counts
the same monomial twice and gives zero. To prevent cancellation we
will isolate one word by recording how often its periodic pieces
repeat.

\subsection{Short periods from few factors}

We start with a combinatorial observation. If a long word has few
distinct factors of a given length, we can describe it by listing
short periods and writing out the intervening letters. We call
each such letter a \emph{literal}. A power
\(u^e\) with \(u\ne\eps\) and \(e\ge1\) has period length \(|u|\).
We allow adjacent powers and an empty list of powers.

\begin{lemma}[Factor graph]\label{lem:factors}
If a finite word has at most \(h\) distinct factors of length \(h\),
where \(h\ge1\), it is a concatenation of fewer than \(2h\) literals
and powers whose period lengths sum to at most \(h\).
\end{lemma}
\begin{proof}
A word shorter than \(h\) needs only literals. Otherwise draw one edge
for each length-\(h\) factor, from its prefix of length \(h-1\) to
its suffix of length \(h-1\), emitting the last letter. For \(h=1\)
the vertex is the empty word. The given word is an initial vertex
followed by the labels of a walk.

Every right-infinite walk, with its initial vertex prepended, gives an
eventually periodic word. Indeed its numbers \(p(j)\) of distinct
length-\(j\) factors satisfy
\[
       1=p(0)\le p(1)\le\cdots\le p(h)\le h.
\]
Each factor has a right extension. Equality at a consecutive pair of
indices forces a unique right extension for every factor at the smaller
index. Finitely many such factors then force eventual periodicity.

If a vertex had two outgoing edges internal to its strongly connected
component, they would emit different letters. Each edge extends to
a loop at the vertex. This gives uncountably many distinct infinite
words, since the first different choice of loop emits a different
letter. Eventually periodic words form a countable set. Thus each
cyclic component is internally a simple directed cycle.

The walk visits each component in a single stretch. In a cyclic
component the complete laps from the entry vertex give one power,
and the remaining proper segment gives literals. A stretch without
a complete lap contributes only literals. The cycles used have at
most \(h\) edges in total. The edges contributing literals, including
those between components, are distinct. They supply at most \(h\)
letters in addition to the initial \(h-1\).
\end{proof}

\subsection{A polynomial matrix size in arbitrary characteristic}

A first witness may have too many distinct factors for
Lemma~\ref{lem:factors} to apply to the whole word. We therefore
cut it into pieces to which the lemma does apply. Two bounds
control the number of cuts. Counting Laurent monomials bounds the
number of distinct factors of length \(h\), and a matrix identity
limits the length of a strictly decreasing sequence of such
factors at disjoint positions. This avoids enumerating subsets
of all words of that length.

\begin{lemma}[Short factors of a first witness]\label{lem:short}
Fix a length admitting a witness and let \(w\) be the lexicographically
first one at that length. Put
\begin{equation}\label{eq:dimension}
 \begin{aligned}
 h&=2P-1, & a&=(P-1)(h-1),\\
 H&=P^2(a+1)\bigl(2(h+a)+1\bigr)^m, &
 M&=1+h(H-1),\qquad D=3hM .
 \end{aligned}
\end{equation}
There are at most \(H\) distinct length-\(h\) factors of \(w\).
The word is a concatenation of fewer than \(2hM\) literals and powers
whose periods have total length at most \(hM\).
\end{lemma}
\begin{proof}
The matrices \(T_v\) of the distinct length-\(h\) factors are
linearly independent over \(\F\). A dependence would express the
matrix of the greatest factor with nonzero coefficient in terms of
matrices of smaller factors. Replacing one occurrence in \(w\) by
each of these factors gives earlier words of the same length.
Their discrepancies vanish, so the common context in~\eqref{eq:word}
would force \(f(w)=0\), contradicting \(f(w)\ne0\).

We cancel the final \(S\) by right multiplication by \(S^{-1}\).
Multiplication by \(\det(I-yE_0)^{h-1}\) then clears the remaining
denominators. Both operations are injective. Each entry is
now a Laurent polynomial from \(h\) letter matrices and \(h-1\)
adjugates. Its \(y\)-degree is at most \(a\), with no negative
powers of \(y\), and each \(x\)-radius is at most \(h+a\).
Counting entries and monomials gives \(H\).

Next, \(w\) cannot contain \(h+1\) disjoint length-\(h\) factors
in strictly decreasing order from left to right. Otherwise let
\(v_i\) run from the start of occurrence \(i\) to just before the
next occurrence, with the last block equal to the last factor.
For \(r=h+1=2P\), the Amitsur--Levitzki identity gives
\[
  \sum_{\pi\in\mathfrak S_r}\operatorname{sgn}(\pi)
       T_{v_{\pi(1)}}\cdots T_{v_{\pi(r)}}=0.
\]
Here is Rosset's argument~\cite{rosset} with the change of
characteristic made explicit. For generic \(P\times P\) matrices
\(B_i\) over a rational polynomial ring, let
\(X=\sum_{i=1}^r e_i B_i\) with exterior generators \(e_i\).
Cyclically moving the first entry around a trace of \(X^{2j}\)
introduces a minus sign, so the trace is zero for \(j\ge1\).
The entries of \(X^2\) lie in the commutative even subalgebra.
Newton's identities give characteristic polynomial \(\xi^P\) for
\(X^2\), and Cayley--Hamilton gives \(X^{2P}=0\). The coefficient
of \(e_1\cdots e_r\) is the alternating sum. Its entries have
integer coefficients, so the identity specializes over every
commutative ring, including in characteristic two.

The original concatenation is uniquely greatest among the permutations
because the first \(h\) letters distinguish any two blocks.
Applying~\eqref{eq:word} in the unchanged context leaves only
\(f(w)\), a contradiction.

For each occurrence of a length-\(h\) factor record the length of
a longest decreasing sequence of disjoint occurrences ending there.
These labels lie in \(\{1,\ldots,h\}\). Two disjoint occurrences
with the same label must be in nondecreasing lexicographic order,
since otherwise the first sequence could be extended by the second
occurrence.

We repeatedly remove the shortest prefix containing \(h+1\) distinct
length-\(h\) factors until no such prefix remains. In each removed
prefix two distinct factors have occurrences with the same label.
We charge the prefix to one such label and order its pair by factor
value. The two occurrences may overlap. Only occurrences in different
prefixes need to be disjoint. Thus, for a fixed label, the larger
value in one pair is at most the smaller value in the next. Each pair
advances at least one place in the ordered list of factor values, so
there are at most \(H-1\) charges per label. Detaching the last letter of each
cut prefix leaves at most \(M\) pieces, each with at most \(h\)
distinct length-\(h\) factors. Lemma~\ref{lem:factors} gives at most
\((2h-1)M+(M-1)\) literals including the detached letters, and
period sum at most \(hM\).
\end{proof}

\begin{lemma}[Detection over any field]\label{lem:alternating}
With \(D\) as in~\eqref{eq:dimension}, if \(f\) is nonzero at length
\(n\), then \([t^n]F\ne0\) over every field.
\end{lemma}
\begin{proof}
To isolate \(w\) we build a graph from the decomposition in
Lemma~\ref{lem:short}. A literal extends the current path by one
edge to a new vertex. For a power, we need only one copy of the
period. We put a cycle spelling it at the current vertex and add
a silent exit from that vertex to a fresh one. One edge of each
cycle carries a fresh indeterminate and all other weights are one.
A period of length \(j\) adds \(j-1\) cycle vertices and one exit
vertex. Including the starting vertex costs at most
\(1+(2hM-1)+hM=D\) vertices. The silent exits are acyclic.
We sum them into a leading closure and a closure after each letter, as
in~\eqref{eq:word}. Between the endpoints the monomial recording the
prescribed lap counts selects exactly one path spelling \(w\), even
for adjacent powers with identical periods. Its coefficient in the
weighted sum at length \(n\) is \(f(w)\). Padding the letter matrices
to size \(D\) and applying the endpoints gives a specialization of the
generic matrix test. A zero matrix polynomial would remain zero under
this operation.
\end{proof}

\section{Matrix entries as constant terms}\label{sec:rational-function}

We can now detect a discrepancy at any prescribed length. To bound
the first such length, we need a single expression for the entire
series. A tensor product makes the balance graph and the detector
read each letter together. Summing over the resulting walks takes
one matrix inverse.

For either choice of \(D\) in Section~\ref{sec:detectors}, set
\[
 \ell=PD,\qquad q=m+1,\qquad z=(x_1,\ldots,x_m,y),
 \qquad d=(\ell+1)(C+2).
\]
Each letter increases the silent-step allowance in~\eqref{eq:silent}
by \(C\). We attach \(t y^{-C}\) to each letter and reserve an
additional \(y^{-C}\) for the initial gap. Thus the matrix to invert is
\[
 B(t)=I_\ell-y E_0\otimes I_D
            -t y^{-C}\sum_{a\in\Sigma} A_a\otimes G_a .
\]
For \(1\le i,j\le D\) we have
\begin{equation}\label{eq:entry}
 \begin{aligned}
 F_{ij}(t)
 &=\CT_z\left[
       \frac{y^{-C}}{1-y}
       \bigl(B(t)^{-1}\bigr)_{(\src,i),(\snk,j)}\right]\\
 &=\CT_z\frac{U(t,z)}{Q(t,z)},\qquad Q=(1-y)\det B(t).
 \end{aligned}
\end{equation}
Here \(U\) is \(y^{-C}\) times the indicated entry of \(\adj B(t)\).
We expand first in \(t\) and then, at a fixed \(t\)-degree, about
\(y=0\). In iterated Laurent series this puts \(t\) outermost and
\(y\) next. Indeed \(B(0)^{-1}=S\otimes I_D\). Expanding the inverse
in \(t\) inserts this factor before the first letter and after every
letter, giving exactly~\eqref{eq:word} summed against \(G_w\).

Both \(U\) and \(Q\) have \(t\)-degree at most \(d\) and all exponents
of each \(z_j\) in \([-d,d]\). Each determinant factor contributes at
most one to the \(t\)-degree and each \(x\)-radius, and at most \(C\)
to the \(y\)-radius. The definition of \(d\) also covers the outside
factors. With graph weights and detector entries treated as distinct
parameters, the total parameter degree is at most \(2\ell\), and the
combined parameter and \(t\)-degree is at most \(3\ell\le d\).
Moreover \(Q(0,z)\) has no negative powers of \(y\) and has
\(y\)-constant coefficient one. At each \(t\)-degree only finitely
many silent counts contribute to the constant term, so its
coefficients are polynomials in the parameters. We can therefore
specialize the series even at points where a differential equation
for it degenerates.

\section{Reading the index in positive characteristic}\label{sec:positive}

How many digits do we need to specify the first nonzero index?
A section of a series extracts the coefficients whose exponent
vectors lie in a given residue class. Such operators are standard
in the study of diagonals~\cite[Section~5]{ab}. Adamczewski, Bostan
and Caruso~\cite[Theorem~3.3]{abc} use invariant spaces to bound
the degree of a linearized polynomial annihilating a generalized
diagonal. Here the dimension of an invariant space bounds the index
of the \emph{first} nonzero coefficient in an iterated Laurent expansion.

In characteristic \(p>0\), Frobenius lets us remove one base-\(p\)
digit at a time. Each step preserves the denominator and the bound
on the support of the numerator, so the dimension of the numerator
space bounds how many digits we need.

Here \(D\) is given by~\eqref{eq:dimension}. For the proof we adjoin
the detector indeterminates to \(\F\) and pass to a perfect closure.
For \(0\le j<p\) the \(j\)-th \emph{section} of a Laurent series is
\[
 \Lambda_j\left(\sum_{a,\nu} c_{a,\nu}t^a z^\nu\right)
       =\sum_{a,\nu} c_{pa+j,p\nu}^{\,1/p} t^a z^\nu .
\]
Selecting arithmetic progressions of exponents respects the iterated
Laurent expansion, including negative exponents. Frobenius gives
\(\Lambda_j(AB^p)=\Lambda_j(A)B\), so
\[
      \Lambda_j(H/Q)=\frac{\Lambda_j(HQ^{p-1})}{Q}.
\]
If \(H\) is supported in the box
\[
     [0,\ell]\times[-\ell,\ell]^m\times[-C\ell,\ell+1],
\]
so is the new numerator. This box contains \(U,Q\) by counting
the \(y^{-C}\) and \(y\) factors in~\eqref{eq:entry}.
Multiplication enlarges the box by a factor of at most \(p\)
and the section rescales it, with digit subtraction only in \(t\).

\begin{proposition}\label{prop:positive}
In characteristic \(p>0\), the box has \(b\) monomials and
\begin{equation}\label{eq:positive}
 \begin{aligned}
 b&=(\ell+1)(2\ell+1)^m\bigl((C+1)\ell+2\bigr),\\
 f\ne0&\ \Longrightarrow\ \exists w\quad f(w)\ne0,\quad |w|<p^{b-1}.
 \end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
If \(f\ne0\), Lemma~\ref{lem:alternating} gives a nonzero entry
\(F_{ij}\) in~\eqref{eq:entry}, with numerator \(U\ne0\).
Let \(V_l\) be the span of the numerators reached from \(U\) by at
most \(l\) sections. These spaces have dimension at most \(b\).
The maps on numerators are additive and semilinear for inverse
Frobenius. Thus \(V_l=V_{l+1}\) implies that \(V_l\) is stable under
all sections. Since \(\dim V_0=1\), the sequence has stabilized by
\(l=b-1\).

On numerators the map \(H\mapsto\CT_{t,z}(H/Q)\) is linear. After
the sections for the base-\(p\) digits of \(n\) have been applied,
least significant digit first, the full constant term is
\([t^n]F_{ij}\) up to the corresponding iterate of inverse Frobenius.
For \(n=0\) the empty sequence is allowed. A nonzero coefficient
therefore gives a nonzero value on the stabilized span. By linearity
some generator must have nonzero value, so an actual sequence of at
most \(b-1\) sections suffices. Its index is less than \(p^{b-1}\),
and a nonzero matrix coefficient at this index requires at least one
nonzero word coefficient.
\end{proof}

The perfect closure was needed only in the proof. For fixed \(c,k\)
the number \(m\) of balances is constant, so \(P,C,H,M,D,\ell,b\)
are polynomially bounded in the graph description. A length below
\(p^{b-1}\) therefore takes only \(O(b\log p)\) bits to write down,
whether or not the field is finite.

\section{Differential equations and rational weights}\label{sec:rational}

In characteristic zero we can read off an index without using its
digits. The operator \(\theta=t\,d/dt\) multiplies each monomial by
its exponent, since \(\theta(t^s)=s t^s\). Comparing the lowest
power of \(t\) in a differential equation for a nonzero entry will
therefore give an integer polynomial having the first nonzero index
as a root. For rational weights it suffices to bound the coefficients
of this polynomial.

In characteristic zero we use \(D=P\). For an integer
polynomial, allowing Laurent monomials, write
\(\norm{U}\) for the sum of the absolute values of its coefficients,
counting all variables including the detector entries. This norm is
submultiplicative. For rational graph weights \(w_e\) let \(\Delta\)
be a common positive denominator and put \(A=\Delta+\sum_e|\Delta w_e|\),
including the initial, final and auxiliary edges. In~\eqref{eq:entry} use
\(\det(\Delta B)\) and \(\Delta\adj(\Delta B)\) in place of the
determinant and adjugate. This leaves the quotient unchanged. Choose an
integer \(H\ge2\) satisfying
\begin{equation}\label{eq:norm}
                   2^H\ge 2\,\ell!\, A^\ell .
\end{equation}
Each entry of \(\Delta B\) has norm at most \(A\). Determinant
expansion and the factor \(1-y\) give
\(\norm{U},\norm{Q}\le 2^H\). When the graph weights themselves are
indeterminates, the same conclusion holds with \(\Delta=1\) and \(A\)
equal to one plus the number of edges.

\subsection{A finite calculation of residue relations}

We need a linear dependence among residues. To obtain enough
columns for a dependence, we also differentiate with respect to
the auxiliary variables. Since a derivative in any \(z_j\) has
zero residue, the difficulty is to keep a nontrivial relation when
we take residues. Integration by parts will let us do so.

Write \(Z=z_1\cdots z_q\) and \(\Res_z=[z_1^{-1}\cdots z_q^{-1}]\).
Then the constant term in~\eqref{eq:entry} is the residue of
\(U/(ZQ)\). Define
\begin{equation}\label{eq:dimensions}
 \begin{aligned}
 R&=\bigl[4(d+1)(q+1)\bigr]^q,\qquad K=(q+1)R,\\
 L&=\bigl[2(d+1)(K+1)+1\bigr]^q .
 \end{aligned}
\end{equation}

\begin{lemma}[Finite residue relations]\label{lem:residue}
Let \(g_0,\ldots,g_R\) be any \(R+1\) derivatives of \(U/(ZQ)\)
of orders at most \(R\), including possibly order zero. Allow
\(\theta\) and derivations of a characteristic-zero coefficient field
that fix \(t,z\) and act coefficientwise on the expansion.
The residues of the \(g_i\) satisfy a nontrivial linear relation over
the coefficient field extended by \(t\). Its coefficients can be
chosen from signed minors on at most \(L\) rows.
\end{lemma}
\begin{proof}
The columns of our matrix are indexed by pairs \((i,\beta)\) with
\(\beta\in\{0,\ldots,R\}^q\). The entry in a \(z\)-monomial row is
its coefficient in \(ZQ^{K+1}\partial_z^\beta g_i\). This clears
denominators since the total order in any column is at most \(K\).
At order \(j\), with numerator \(N\) and denominator \(ZQ^{j+1}\),
differentiating in \(z_a\) gives the numerator
\[
 Q\bigl(\partial_{z_a} N-z_a^{-1}N\bigr)
          -(j+1)N\partial_{z_a}Q
\]
over \(ZQ^{j+2}\). For the other derivations use the same rule
without the term \(-z_a^{-1}N\). Thus the \(z\)-radii at order
\(j\) are at most \((d+1)(j+1)\). Padding with powers of \(Q\)
leaves at most \(L\) rows. Since \(K+1\le(q+1)(R+1)\),
\[
   L\le R(R+1)^q < (R+1)^{q+1},
\]
and the last quantity is the number of columns.

For a maximal independent set of columns, Cramer's rule on independent
rows expresses a column outside the set as a combination of those
inside. Clearing the determinant gives a nonzero relation with signed
minors as coefficients. At rank zero a single column with coefficient
one suffices.

After division by the common denominator, taking residues directly
could annihilate every term. To avoid this, let \(\beta\) have least
total degree among the indices occurring with nonzero coefficient.
We multiply by \(z^\beta\) before taking residues. Formal integration
by parts gives
\[
 \Res_z\bigl(z^\beta\partial_z^\gamma g_i\bigr)
    =(-1)^{|\gamma|}\Res_z\bigl((\partial_z^\gamma z^\beta)g_i\bigr)
\]
because a derivative has zero residue. For \(|\gamma|\ge|\beta|\)
only \(\gamma=\beta\) can survive. Its common factor is
\((-1)^{|\beta|}\beta!\ne0\), where \(\beta!=\prod_a\beta_a!\).
At least one chosen coefficient remains. This supplies the desired
relation even when all original columns involved derivatives in \(z\).
\end{proof}

\subsection{The first nonzero coefficient}

\begin{proposition}\label{prop:rational}
For rational weights a nonzero discrepancy has a witness of length
at most \(\Nrat\), where
\begin{equation}\label{eq:rational}
  V=\bigl[2^H\,4(d+1)(K+1)\bigr]^{K+1},
  \qquad \Nrat=L!\,V^L .
\end{equation}
\end{proposition}
\begin{proof}
For \(f\ne0\), Lemma~\ref{lem:gram} supplies a nonzero entry
\(g(t)=F_{ij}(t)\). Lemma~\ref{lem:residue} applied to
\(g_i=\theta^i(U/(ZQ))\) gives a relation whose coefficients are
signed minors. We first bound their norms.
The padded numerator of each column has norm at most \(V\).
Indeed the \(t\)-degree at order \(j\) is at most \(d(j+1)\).
In the quotient rule the multiplier from differentiating the numerator
is bounded by \((d+1)(K+1)\), the extra inverse monomial costs at
most one more, and differentiating \(Q\) costs at most \((j+1)d\).
The total per step is at most \(4(d+1)(K+1)\) times the norm of
\(Q\). Padding is cheaper, and the initial norm is at most \(2^H\).
Each signed minor therefore has norm at most \(L!\,V^L\).

Since residue commutes with \(\theta\), the relation involves just
\(g,\theta g,\ldots,\theta^R g\). Collecting the minor coefficients
by powers of \(t\), placing these powers to the left of the operators
and cancelling their largest common power of \(t\) gives
\begin{equation}\label{eq:indicial}
   \bigl[P_0(\theta)+tP_1(\theta)+\cdots+t^aP_a(\theta)\bigr]g=0,
                 \qquad P_0\ne0 .
\end{equation}
The \(P_i\) are polynomials with integer coefficients in the detector
entries and the operator argument. If \(s=\ord_t g\), comparison at
\(t^s\) gives \(P_0(s)[t^s]g=0\), hence \(P_0(s)=0\). We call
\(P_0\) the \emph{indicial polynomial}. This first comparison gives
an identity in the detector entries. Now the coefficient of any
detector monomial occurring in \(P_0(X)\) is a nonzero integer
polynomial in \(X\) vanishing at \(s\). Each of its coefficients
has absolute value at most \(L!\,V^L\).

If \(s>0\), divide this integer polynomial by its largest power of
\(X\). Its nonzero constant coefficient is divisible by \(s\).
This gives \(s\le\Nrat\), also true for \(s=0\).
A nonzero coefficient at \(s\) requires a witness at that length.
\end{proof}

For fixed \(c,k\), the graph has polynomial size and \(m,q\) are
constant. Thus \(P,C,d,R,K,L\) are polynomially bounded. The product
of the binary denominators supplies a \(\Delta\) of polynomial bit
length, and one can take \(H\) polynomial in the input size.
Consequently \(\log_2\Nrat\) is polynomially bounded.

\section{A weight-independent bound in characteristic zero}\label{sec:uniform}

The rational length bound depends on the heights of the weights.
Bounding the order of the differential equation alone cannot remove
this dependence. The equation
\((\theta-\lambda)t^\lambda=0\) has order one for every
\(\lambda\in\mathbb N\). To remove the dependence on the weights,
we let them vary in a formal family. The parameter derivatives
commute with \(\theta\), and this will force the indicial roots
of a suitable equation to stay constant.

There is still a difficulty at exceptional parameter values.
For example, the series \(g=t(x-v^2)^3+t^4\) satisfies
\[
    \bigl[(x-v^2)^3(\theta-1)+t^3(\theta-4)\bigr]g=0.
\]
The indicial root is one throughout \(x\ne v^2\). On \(x=v^2\)
the entire indicial polynomial vanishes and the order jumps to
four. The vanishing coefficient itself tells us how to proceed.
Differentiating \((x-v^2)^3\) twice in \(x\) gives \(6(x-v^2)\),
whose differential is nonzero there. We can restrict the parameters
to its zero set and derive a new equation on this smaller family.
In general we must bound both the size of the equations obtained
in this way and the number of restrictions.

\subsection{Parameters and the bound}

Let \(u=(u_1,\ldots,u_n)\) consist of all graph edge weights and
all detector entries, each given an independent coordinate. In this
section \(n\) counts parameters. The point \(a\) of interest is in
the field of the original weights extended by the independent detector
entries. For \(f\ne0\), Lemma~\ref{lem:gram} supplies a scalar entry
of~\eqref{eq:entry} nonzero at \(a\). We fix this entry throughout.
We use the symbolic choice of \(H\) in~\eqref{eq:norm} and the
dimensions in~\eqref{eq:dimensions}. For a given family, \(J\) bounds
the number of derivative symbols and \(T\) bounds the operations in
Lemma~\ref{lem:cost}. The size bound \(S_i\) applies after \(i\)
restrictions. Explicitly,
\begin{equation}\label{eq:sizes}
 \begin{aligned}
 J&=(n+2)^{R+1},\\
 M_0&=20+n+q+d+R+K+L+J,\\
 T&=2^{M_0^{12}},\qquad B_0=4^T,\\
 S_0&=\max\{20+n,d,H\},\\
 S_{i+1}&=(B_0S_i)^{10(n+2)}\qquad(0\le i<n).
 \end{aligned}
\end{equation}

\begin{proposition}\label{prop:uniform}
In characteristic zero a nonzero discrepancy has a witness of length
at most \(\Nzero\), where
\begin{equation}\label{eq:uniform}
 \begin{aligned}
    E&=B_0 S_n,\qquad W=\bigl((n+1)E+1\bigr)^n,\\
    \Nzero&=W!\,(3\cdot 2^E)^W .
 \end{aligned}
\end{equation}
\end{proposition}

All these numbers can be fixed from the graph and the alphabet.
If edges of zero weight occur, one may use the structural counts before
deleting them as upper bounds, padding with inactive parameters. The
silent-step argument is applied only after deletion. Writing
\(a_0=10(n+2)\), the recurrence in~\eqref{eq:sizes} gives
\[
  S_n=B_0^{a_0+\cdots+a_0^n}S_0^{a_0^n}
        \le (B_0 S_0)^{(a_0+1)^{n+1}} .
\]
In particular the iteration uses a fixed power at each step and the
bound is elementary.

The proof follows the example above. At each step we work on a
family through \(a\) defined by \(i\) equations with independent
differentials there. Sections~\ref{sec:family} and~\ref{sec:roots}
give an indicial polynomial whose roots are constant on the family.
If the polynomial remains nonzero at \(a\), we can eliminate the
parameters and bound the order. If it vanishes there, we use the
size and order estimates of Sections~\ref{sec:cost}
and~\ref{sec:deformation} to find one more independent equation
of size at most \(S_{i+1}\) (Section~\ref{sec:cut}). Each time
we repeat the argument we have one fewer free coordinate.

\subsection{Formal families and commuting operators}\label{sec:family}

At the \(i\)-th iteration the integer polynomials \(g_1,\ldots,g_i\)
vanish at \(a\) and have an invertible Jacobian minor there in \(i\)
pivot coordinates \(X\). Initially the list is empty. The remaining
\(n-i\) coordinates \(v\) vary by independent formal increments at
\(a\). The equations \(g_1=\cdots=g_i=0\) determine the pivots as
formal series with their specified constant terms. In every positive
total degree the same invertible Jacobian minor gives the linear
system for the new coefficients.

Let \(K_0\) be the field generated over \(\Q\) by all these coordinate
germs in the fraction field of the formal power series ring. The free
coordinates are algebraically independent. The partials \(\delta_j\)
in their increments preserve \(K_0\), since implicit differentiation
gives
\[
      \delta_j X=-(\partial_X g)^{-1}\partial_{v_j}g ,
      \qquad g=(g_1,\ldots,g_i)^{\mathsf T}.
\]
They commute with one another and with \(\theta\). Denote the chosen
entry on the family by \(f_0(t)\). Its coefficients are polynomials
in the germs by Section~\ref{sec:rational-function}. Evaluation at zero
increments gives the chosen nonzero series, so \(f_0\ne0\).

\begin{lemma}[Commuting system]\label{lem:system}
There is a \(K_0(t)\)-space \(V_0\) of dimension at most \(R\), with
commuting additive operators \(\nabla_\partial\) for
\(\partial=\theta,\delta_1,\ldots,\delta_{n-i}\), satisfying
\[
 \nabla_\partial(cv)=(\partial c)v+c\nabla_\partial v .
\]
There is a linear map \(V_0\to K_0((t))\) intertwining these operators
with the indicated derivations and sending a vector \(e\) to \(f_0\).
The construction uses only the finite relations of
Lemma~\ref{lem:residue}, linear algebra and differentiation.
\end{lemma}
\begin{proof}
Finite residue relations bound the dimension, but a finite list of
them need not capture every identity among derivatives. We first
construct the operators from the list and then enforce commutation
without changing the series they represent.

There are at most \(J\) formal symbols for ordered derivatives of
\(f_0\) of orders zero through \(R\), including \(e\) for \(f_0\)
itself. While more than \(R\) symbols remain, Lemma~\ref{lem:residue}
applied to the corresponding derivatives of \(U/(ZQ)\) gives a relation
on any \(R+1\) of their residues. We record this relation and remove
a symbol with a nonzero coefficient. Each relation expresses its
removed symbol in terms of later ones, so the relations are independent.

In the quotient by the recorded relations the symbols span a space of
dimension at most \(R\). Evaluation in the actual series factors through
this space, so \(e\) survives. For some \(j<R\) the spans through
orders \(j\) and \(j+1\) coincide, since the order-zero span already
has dimension one. We choose a basis of the span through order \(j\)
from its symbols, including \(e\). The next derivative of each basis
symbol has an expression in this basis. These expressions and the
displayed product rule define operators that evaluation intertwines
with actual differentiation.

Since the underlying derivations commute, each commutator of our
operators is \(K_0(t)\)-linear and has image in the kernel of
evaluation. Starting with the span of all commutator images on the
basis, we enlarge it by applying all the operators to a basis of the
current span until it stabilizes. The product rule ensures invariance
at that point, and there are at most \(R\) strict increases. Every
vector added still evaluates to zero. In the quotient by this
invariant subspace the operators commute and \(e\) still maps to
\(f_0\ne0\).
\end{proof}

We now extract a scalar equation from the system of
Lemma~\ref{lem:system}. We use the \emph{first} vector in
\(e,\nabla_\theta e,\nabla_\theta^2e,\ldots\) that lies in the span
of its predecessors in \(V_0\). Stopping at the first dependence
ensures that these predecessors form a basis of the cyclic span
of \(e\).

We represent the coefficients of the dependence by rational functions
in \(u,t\), clear denominators over the integers and remove the common
power of \(t\) in \(K_0[t]\), discarding lower coefficients that vanish
identically on the family. This gives an equation of the
form~\eqref{eq:indicial} for \(f_0\) with \(P_0\ne0\) over \(K_0\).
We retain polynomial representatives of its coefficients. Since the
coefficients of \(f_0\) are regular at \(a\), the cleared equation
holds there coefficient by coefficient, even if some denominators
used in its construction vanish there.

\subsection{Constancy of the indicial roots}\label{sec:roots}

If an exponent \(\lambda\) varies with a parameter, differentiating
\(t^\lambda\) introduces a factor of \(\log t\). Repeated
differentiation would then give arbitrarily large logarithmic
degrees in a single finite-dimensional space. To make this argument
precise we must account for two complications. Roots can differ by
integers, and the cyclic span used to obtain the scalar equation
need not be stable under parameter differentiation.

\begin{lemma}\label{lem:roots}
Each root of \(P_0\) from the first dependence is algebraic over
\(\Q\). If \(P_0\) specializes to a nonzero polynomial at \(a\), then
the order \(s\) of the entry at \(a\) satisfies \(P_0(s)=0\) already
in \(K_0\).
\end{lemma}
\begin{proof}
Over an algebraic closure \(k_0\) of \(K_0\), every root of \(P_0\)
is an integer translate of a root \(\lambda\) for which no
\(\lambda+j\), \(j\) a positive integer, is a root. This follows from
finiteness of the root set. The derivations extend uniquely to the
algebraic extension by differentiation of minimal polynomials in
characteristic zero. Their commutators remain zero by uniqueness.
We extend scalars in \(V_0\) accordingly.

For such a \(\lambda\), let \(b\) be a formal logarithm and
\(t^\lambda\) a basis symbol. We work in the space
\[
       \mathcal H_\lambda=t^\lambda k_0((t))[b],
       \qquad \theta b=1,\qquad \theta(t^\lambda)=\lambda t^\lambda .
\]
The scalar equation~\eqref{eq:indicial} has a solution
\(t^\lambda(1+O(t))\) in this space. At positive offset \(j\) the
coefficient is determined by division by \(P_0(\lambda+j)\). Mapping
\(e\) to this solution and its successive iterates to the successive
\(\theta\)-derivatives defines a \(k_0(t)\)-linear map
intertwining \(\nabla_\theta\) with \(\theta\) on the cyclic span of
\(e\). Indeed the vectors before the first dependence form a basis
there, and the scalar equation enforces the dependence.

A parameter derivative can leave the cyclic span. To apply the map
after repeated differentiation we extend its domain to the whole
system, allowing logarithms in the extension.
Suppose it is already defined on a \(\nabla_\theta\)-stable subspace.
In the quotient, a new nonzero vector and its iterates have a first
dependence. Lifting it gives a scalar inhomogeneous equation for the
image of the new vector, with right-hand side in
\(\mathcal H_\lambda\). Its operator is nonzero over \(k_0(t)\).
Clearing denominators and dividing by the common power of \(t\)
puts it in the form of~\eqref{eq:indicial} with some nonzero lowest
polynomial \(P\). After removing \(t^\lambda\) from the right-hand
side, we start at a lower bound for its exponents and set earlier
coefficients to zero. At offset \(j\) the equation for a new
polynomial in \(b\) has operator
\[
                        P(\lambda+j+d/db).
\]
This operator is onto \(k_0[b]\). We factor out the largest power of
\(d/db\) dividing it, which we can invert on a prescribed right-hand
side by repeated integration.
The remaining operator has nonzero constant term and is invertible on
each space of bounded-degree polynomials by a finite geometric series.
Starting with the degree bound of the right-hand side, we need to
increase the bound on the degree in \(b\)
only at a zero of \(P(\lambda+j)\). There are finitely many such
offsets, and earlier terms differentiated by polynomials in \(\theta\)
do not increase that degree. Thus the solution lies in
\(\mathcal H_\lambda\) with a uniform finite logarithmic degree.
The solution and its derivatives extend the map to the enlarged
subspace. Finitely many extensions give a nonzero map \(\phi\) on the
full system.

In fact the space of \emph{all} linear \(\theta\)-intertwining maps
from this system to \(\mathcal H_\lambda\) is finite-dimensional
over \(k_0\). In basis coordinates, after removing
\(t^\lambda\), their images solve one first-order homogeneous system
over \(k_0((t))(b)\). The \(\theta\)-constants of this field are
\(k_0\). To see this, expand an element in \(t\) with coefficients
rational in \(b\). The coefficient at \(t^j\) of a constant satisfies
\(R'(b)+jR(b)=0\). For \(j\ne0\) a nonzero rational solution is
excluded by comparing degrees after clearing denominators, and at
\(j=0\) the coefficient is constant.

Columns solving the same first-order system and independent over its
constants are independent over the field. Indeed, in a shortest
dependence we can normalize one coefficient to one. Differentiating
and subtracting the system matrix applied to the relation gives a
shorter dependence unless all coefficients are constants. It follows
that the space of maps has dimension at most \(\dim V_0\). A finite
basis of maps thus gives a common bound on the logarithmic degrees of
their values on any fixed basis of \(V_0\).

We can now differentiate within this space. For any free partial
\(\delta\), its action on the formal symbols is given by
\[
       \delta b=\delta t=0,\qquad
       \delta(t^\lambda)=(\delta\lambda)b\,t^\lambda .
\]
This action commutes with \(\theta\), as is seen on the two formal
symbols. The product rules cancel the derivatives of scalars, and
\(\nabla_\delta\) commutes with \(\nabla_\theta\). Hence
\[
    v\longmapsto \delta\bigl(\phi(v)\bigr)-\phi(\nabla_\delta v)
\]
is again a linear \(\theta\)-intertwining map. If \(\delta\lambda\ne0\),
this operation increases the maximum \(b\)-degree of the images of
the basis vectors by exactly one. Only the derivative of \(t^\lambda\)
contributes to that new degree. Iterating from the nonzero map just
constructed gives maps of strictly increasing degrees, impossible in
a finite-dimensional space over \(k_0\). Thus every free partial kills
\(\lambda\), and hence also its integer translates.

To identify the constants, observe that \(K_0\) is algebraic over
\(\Q(v)\). In fact any derivation
killing \(v\) must kill the pivots by the invertible Jacobian.
A transcendental extension would admit a nonzero such derivation by
differentiating a transcendence basis and extending through the
separable algebraic part. Now differentiate the monic minimal
polynomial of a root over \(\Q(v)\). Since the free partials kill
the root, minimality forces them to kill each coefficient. Those
rational functions belong to \(\Q\). This also proves algebraicity
when there are no free variables.

Finally, making \(P_0\) monic in its polynomial argument gives
coefficient ratios that lie in \(K_0\) and are algebraic
over \(\Q\), by the assertion about roots. These ratios are already
constant as germs, before specialization. Indeed their partials
vanish, and the fraction
field of the power series ring embeds in an iterated Laurent field
whose joint constants are the ground constants, by termwise
differentiation. Thus \(P_0\) is a common germ times a polynomial
with constant coefficients. If \(P_0\) survives at \(a\), the common
germ is nonzero there. Comparing the first coefficient of the
specialized equation gives the same root \(s\) before specialization,
as claimed.
\end{proof}

\subsection{Size of the finite calculations}\label{sec:cost}

If \(P_0\) survives specialization, Lemma~\ref{lem:roots} lets us
work with its roots on the whole family. If it vanishes, we will
differentiate one of its coefficients along the family. In either
case we need bounds on polynomial representatives of \(P_0\) before
specialization.

An integer polynomial has size at most \(S\) if its total degree is
at most \(S\) and its coefficient norm at most \(2^S\). An element of
\(K_0(t)\) has size at most \(S\) if it admits a representation as a
quotient of two such polynomials in \(u,t\) with denominator nonzero
in that field.

\begin{lemma}\label{lem:cost}
If the \(i\) defining equations have size at most \(S_i\), one can
take the cleared polynomial \(P_0(u,\xi)\), with \(\xi\) the operator
argument, of size at most \(D_i=B_0S_i\). The same bound holds for
the coefficients of the polynomial vector fields obtained by multiplying
the free partials by the pivot Jacobian determinant.
\end{lemma}
\begin{proof}
At each \(z\)-monomial the coefficient polynomials of \(U,Q\) have
size at most \(S_i\) by~\eqref{eq:norm} and the combined degree bound
in Section~\ref{sec:rational-function}. For \(S\ge2\), an addition,
subtraction, multiplication, division by a nonzero element, or ordinary
partial derivative of representatives of size at most \(S\) produces
size at most \(4S\). For instance a quotient derivative has numerator
norm at most \(2S\,2^{2S}\) and degree at most \(2S\). The implicit
partials follow by the chain rule from ordinary partial derivatives
of the representatives and Cramer's rule for the pivots. Multiplication by
the common Jacobian determinant gives polynomial vector fields directly
from these minors.

The family changes after each restriction, so we need an operation
count independent of \(S_i\). For brevity write \(M=M_0\).
For a given family it suffices to count the operations along one
valid sequence of choices of independent rows and columns. We can
fix those choices in advance. The size estimate requires neither
factorization nor reduction modulo the defining equations.

\begin{itemize}
\item Across all derivative symbols there are at most
\(J(R+1)^q\le M^2\) columns, since \((R+1)^q\le L\). Each intermediate
Laurent array has at most \(L\) entries. Computing a column from
scratch takes at most \(K\) differentiations and \(K\) padding
multiplications. A convolution takes at most \(L^2\) pairs of entries.
Coefficient differentiation uses at most \(n+1\) ordinary partials
and a dot product with the implicit derivatives. The integer factors
from \(z\)-differentiation are bounded by \((d+1)(K+1)+1\).
Even constructing these integers by unit additions, we can allow
\(20M^3\) scalar operations per pair. These arrays cost at most
\(M^2\cdot 2M\cdot M^2\cdot20M^3=40M^8\) operations.
\item The implicit Jacobian minors are computed once. The elimination
has at most \(J\) iterations. Its matrices have at most \(L\) rows and
\((R+1)^{q+1}\le M^2\) columns. The derivative symbols and their
basis expressions use at most \(J\) coordinates. For each pair of
operators we start with the images of the basis vectors under their
commutator. At most \(R+1\) rounds follow, each adding at most
\((n+1)R\) vectors.
At most \(R\) steps find the cyclic dependence. These lists fit within
\(M^4\) matrix calculations of dimensions at most \(M^4\). With
independent rows and columns fixed, one Cramer numerator per entry
and ordinary cubic matrix products suffice. A budget of \(10M^{14}\)
operations or determinant calls per calculation covers the dot products
for differentiation, the polynomial numerators of the vector fields,
clearing at most \(R+1\) denominators and collecting the coefficients
in \(\xi\).
\end{itemize}

Thus fewer than \(M^{20}\) operations suffice when a determinant counts
as one call. A determinant of order at most \(M^4\) needs at most
\(2M^4(M^4)!\) scalar operations by expansion. Since \(M\ge20\) and
\(\log_2 M\le M\),
\[
 M^{20}\bigl(1+2M^4(M^4)!\bigr)\le 2^{M^{12}}=T .
\]
Taking a polynomial coefficient cannot increase size. The bound
\(4^T S_i=D_i\) follows for the entire polynomial before any division
by its leading coefficient in \(\xi\), and for the vector fields.
\end{proof}

\subsection{A local order bound by deformation}\label{sec:deformation}

The order of vanishing of a coefficient at the chosen point of the
family controls how many derivatives we need to obtain an equation
with nonzero differential. We allow different degree bounds for
the defining equations.

\begin{lemma}[Order on an implicit curve]\label{lem:curve}
Over any field let \(f_1,\ldots,f_h\) be polynomials in
\(Y_1,\ldots,Y_h\) of degrees at most \(d_1,\ldots,d_h\), respectively,
where all \(d_j\ge1\). Suppose \(f_2,\ldots,f_h\) vanish at the
origin and their Jacobian in \(Y_2,\ldots,Y_h\) is invertible there.
On their formal branch with \(Y_1=w\) and all other coordinates zero
at \(w=0\), a nonzero restriction of \(f_1\) has order at most
\(\prod_{j=1}^h d_j\).
\end{lemma}
\begin{proof}
Only the case of positive order \(s\) needs proof. We bound \(s\)
by the dimension of a quotient that is easy to estimate at a second
parameter value. Over the rational function field in \(\eta\), the
deformed equations are
\[
               F_j=(1-\eta)f_j+\eta Y_j^{d_j}\qquad(1\le j\le h).
\]
The dimension of the polynomial ring modulo these \(F_j\) is at most
\(\prod_jd_j\). Put \(a'=1+\sum_j(d_j-1)\). In the polynomials
of degree at most \(a'\), take all monomials with exponents strictly
below the respective \(d_j\), together with all products of \(F_j\)
by monomials of degree at most \(a'-d_j\). At \(\eta=1\) these polynomials span
the whole space, so a full minor is nonzero there and hence also
over the rational function field.
Every degree-\(a'\) monomial therefore reduces to smaller degree
modulo the equations. Factoring off a degree-\(a'\) monomial gives
the reduction for higher degrees by induction.

Conversely \(1,Y_1,\ldots,Y_1^{s-1}\) are independent in the quotient.
The original invertible Jacobian lets us solve \(F_2=\cdots=F_h=0\)
formally in \((\eta,w)\) with \(Y_1=w\). Let \(T_1(\eta,w)\) be the
value of \(F_1\) there. Its reduction \(T_1(0,w)\) has order \(s\).
A dependence, after clearing all denominators in the ideal identity
and making the substitution, gives
\[
        \sum_{j<s} a_j(\eta)w^j=T_1(\eta,w)R_1(\eta,w)
\]
with polynomial coefficients on the left, some nonzero, and a formal
series \(R_1\) on the right. If \(\eta\) divides the left side it
divides \(R_1\), because \(T_1(0,w)\ne0\). We can therefore cancel
the entire common power of \(\eta\) and then set \(\eta=0\).
The left side becomes a nonzero polynomial of degree below \(s\),
whereas the right side is divisible by a series of order \(s\).
This contradiction proves independence.
\end{proof}

The two specializations have different roles. At \(\eta=1\) we
obtain a spanning set over the rational function field. At \(\eta=0\)
we recover the order on the original branch. We now use
Lemma~\ref{lem:curve} with a common degree bound.

\subsection{When the indicial polynomial vanishes}\label{sec:cut}

Suppose all coefficients of \(P_0\) in its argument vanish at \(a\).
Since \(P_0\ne0\) over \(K_0\), some coefficient \(g\) is nonzero on
the family. Its order \(h\) in the formal increments is positive and
finite, so there is at least one free coordinate. Over the infinite
ground field we can restrict the increments to a line on which the
degree-\(h\) initial form is nonzero. This preserves the order \(h\).
After translating the pivots to the origin, the resulting
\(i+1\) variables are the line parameter and the \(i\) pivot offsets.
The constraints still have an invertible pivot Jacobian at zero.
The constraints and \(g\) have degrees at most \(D_i\) by
Lemma~\ref{lem:cost}, so
Lemma~\ref{lem:curve} gives
\[
                         h\le D_i^{\,i+1}.
\]

Let \(J_X\) be the pivot Jacobian determinant. The polynomial vector
fields of Lemma~\ref{lem:cost} act on the family by \(J_X\delta_j\),
where \(J_X\) is a unit at \(a\). A monomial of degree \(h\) with
nonzero coefficient in the initial form of \(g\) specifies \(h\)
directions of differentiation, counted with multiplicity. We apply
\(h-1\) of the corresponding vector fields, leaving one direction
unused.
The resulting polynomial vanishes at \(a\), but its linear part on
the family is nonzero. Indeed, the leading terms come from ordinary
partials of the initial form multiplied by \(J_X(a)^{h-1}\).
Terms in which a derivative hits a multiplier have higher order.
Only the chosen monomial contributes to the coefficient of the
remaining coordinate, and its factorial factors survive in
characteristic zero. For \(h=1\) the polynomial is \(g\) itself.
Its Jacobian row is independent of the old rows, since the old
equations vanish along the family. Adjoining it thus gives an
invertible \((i+1)\)-row minor.

To check its size, write \(D=D_i\) locally. Applying a polynomial
vector field of size at most \(D\) to a polynomial of size \(b\ge2\)
gives size at most
\[
              b+D+\left\lceil\log_2((n+1)(b+1))\right\rceil .
\]
This follows by summing at most \(n\) products of a vector field coefficient
and a derivative of norm at most \(b2^b\). While
\(b\le D^{10(n+2)}\), the increment is at most \(D^4\), since
\(D\ge n+20\) and \(\log_2 D\le D\). Starting at \(D\), even
\(D^{n+1}\) increments give at most
\(D+D^{n+5}<D^{10(n+2)}=S_{i+1}\). Induction thus justifies the
bound at every step. After at most \(n\) cuts some indicial polynomial
must survive, since with no free variables a nonzero germ is constant.

\subsection{An integer polynomial for the surviving root}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:uniform}]
On the surviving family with \(i\) pivots \(X\) and free coordinates
\(v\), let \(s\) be the order at \(a\). By Lemma~\ref{lem:roots} the
identity \(P_0(u,s)=0\) holds on the entire family. We can therefore
eliminate \(X\) by a determinant and then extract a coefficient in
\(v\), without any estimate on the arithmetic of \(a\).

The \(g_j\) and \(P_0(u,\xi)\) have size at most \(E\). Keeping \(v\)
and \(\xi\) indeterminate, put
\[
 g_j^*=(1-\eta)g_j+\eta X_j^E,\qquad
 P^*=(1-\eta)P_0+\eta,\qquad a'=i(E-1)+E .
\]
In the space of \(X\)-polynomials of degree at most \(a'\), take the
coefficient columns of all monomial multiples of these \(i+1\)
polynomials with multiplier degree at most \(a'-E\).
At \(\eta=1\) every monomial occurs as a column. If some exponent
is at least \(E\), the monomial is a multiple of the corresponding
\(X_j^E\). Otherwise its degree is at most \(i(E-1)\), so it occurs
as a multiple of \(P^*=1\).
Select one column per monomial to form a square matrix with determinant
\(D_1(\eta,v,\xi)\) nonzero at \(\eta=1\). Its row count is at most
\((a'+1)^i\le W\). Each entry has norm at most \(2\cdot 2^E+1\),
including the variables \(v,\xi,\eta\), whence
\[
                        \norm{D_1}\le W!\,(3\cdot 2^E)^W .
\]

In the product of the selected matrix with its adjugate, the column
indexed by the constant monomial expresses \(D_1\) itself in the ideal
of the deformed polynomials. The pivot minor is invertible at the
pivot germs, so over \(K_0\) we can solve the deformed pivot equations
in formal series in \(\eta\) starting at those germs. Substitution
leaves \(D_1\) a multiple of the substituted \(P^*\) in \(K_0[\xi][[\eta]]\).
At \(\eta=0\) the substituted factor reduces to \(P_0\), a nonzero
polynomial in \(\xi\). Its order in \(\eta\) is therefore zero.
The lowest nonzero coefficient of \(D_1\) in the deformation
parameter is \(P_0\) times the lowest nonzero coefficient of the
other factor. This coefficient of the determinant remains nonzero
in \(K_0[\xi]\) by algebraic independence of \(v\).

At \(\xi=s\) it vanishes identically in \(v\), since \(P_0(u,s)=0\)
on the family. Selecting a nonzero coefficient in \(v\) gives an integer
polynomial in \(\xi\) with root \(s\). Its norm is at most
\(\norm{D_1}\). The divisibility argument of Proposition~\ref{prop:rational}
gives \(s\le\Nzero\). If \(i=0\) the matrix has just the one
constant monomial, so the argument includes that case as well.
The nonzero entry at index \(s\) requires a word of length \(s\)
with nonzero discrepancy, proving~\eqref{eq:uniform}.
\end{proof}

\section{Decision and complexity}\label{sec:decision}

The witness bound limits the search. For the polynomial-space
algorithms with fixed \(c,k\), a candidate length can be exponential
while its binary representation has polynomial size. We need to test a whole length
without storing a witness. Over the rationals we synchronize two paths
to sum squares. In positive characteristic we compute the coefficient
of one detector monomial at a time. For small primes, linear algebra
also lets us test all lengths at once.

\subsection{Deciding equality}

For a supplied bound \(k\) the algorithm constructs the graph of
Section~\ref{sec:balances} and enumerates words in order of increasing
length \(n\), starting at zero. The search covers \(n<p^{b-1}\) in
characteristic \(p>0\) and \(n\le\Nzero\) in characteristic zero.
For rational weights one may use \(n\le\Nrat\) instead.
For each word the algorithm enumerates paths with at most
\(C(n+1)\) silent edges, sums the weights of the balanced paths and
tests the result for zero. Lemmas~\ref{lem:paths} and~\ref{lem:silent}
justify the finite sum. Propositions~\ref{prop:positive},
\ref{prop:rational} and~\ref{prop:uniform} guarantee equivalence if
and only if every sum is zero. The algorithm need not construct a
perfect closure, compute a formal family or select symbolic minors.

Even with \(k\) in binary, the state records and the formula for
\(m\) give elementary bounds on the graph size. The factorials,
products and powers in the length estimates preserve elementary
growth, and~\eqref{eq:sizes} admits the closed bound given after
Proposition~\ref{prop:uniform}.

Effectiveness alone gives no uniform bit bound for field operations.
For example, we can augment a presentation
of \(\Q\) by names \(u_x\) denoting one or two according as the
string \(x\) belongs or does not belong to a fixed decidable language
outside \(\mathsf{PSPACE}\). Decoding these names before performing
arithmetic gives an effective field. Yet comparing \(u_x\) with one
on the empty word alone would decide that language.

For the bit complexity upper bounds we assume explicit input, unit
updates and fixed \(c,k\). An explicit extension field comes with
a listed basis over \(\Q\) or \(\mathbb F_p\), coordinates for one
and the weights, and a multiplication table in that basis. Rationals
are binary numerator--denominator pairs. In positive characteristic
the base field elements are residues modulo a supplied prime \(p\),
encoded in binary unless stated otherwise. We assume the field data
are valid.

To reduce to the base field, we first delete zero weights and then
replace each remaining weight by its matrix of multiplication on row
coordinates. Each state also records a basis index. The initial
vector represents one before the initial choice, and a final
projection selects one output coordinate. By matrix multiplication,
summing over the index paths gives precisely that coordinate of the
original sum. Every original path has finitely many lifts, all
with the same input and updates. Each matrix entry is a sum of
products of input coordinates and structure constants, so both the
bit length of an entry and the growth in description size are
polynomial, even for binary rationals. It suffices to test each
coordinate against zero. Any witness for a coordinate is also a
witness for the original machines. Section~\ref{sec:parameters}
uses this same reduction for weights with independent parameters.

\subsection{Testing a whole length over the rationals}\label{sec:space}

In the opening example the discrepancies on \(ab\) and \(ba\)
canceled. Over the rationals we can prevent this by squaring each
discrepancy \emph{before} summing over words of the same length.
We obtain
\[
                        A_n=\sum_{|w|=n}f(w)^2 .
\]
Over \(\Q\), \(A_n=0\) exactly when every discrepancy at length \(n\)
vanishes. Expanding \(f(w)^2\) pairs two balanced paths reading \(w\).
Their silent steps need not occur at the same times, so allowing all
interleavings would count a pair more than once.

Let \(H_n=C(n+1)\). A vertex of the synchronized graph stores a
vertex and a balance vector for each copy, two silent counts bounded
by \(H_n\), a common letter count bounded by \(n\), and a phase.
The interval \([-H_n-n,H_n+n]\) contains every possible partial balance
within these budgets. The initial vertex has both copies at their
sources in phase one with all counts and balances zero.

Each gap has the same order of moves. In phase one only the first
copy may take silent edges. An edge of weight one switches to phase
two, where only the second copy may take silent edges. Each silent
edge retains its weight and increments its own count. If fewer than
\(n\) letters have been read, the gap ends in phase two with a pair
of edges reading the same letter, weighted by the product of their
weights. This increments the common count and restores phase one.
In the last gap, phase two can end only when both copies are at
their sinks with zero balances. A unit-weight exit then leads to a
common terminal vertex with a single unit-weight loop.

Thus each ordered pair has a unique interleaving, even for \(n=0\).
There are \(n+1\) switches, \(n\) letter pairs, one exit and at most
\(2H_n\) silent steps. The loop gives each such pair a unique padding
to length
\[
                         J_n=2H_n+2(n+1).
\]
Multiplying every edge weight by \(\Delta^2\), including the weights
of the switches, exit and loop, clears all denominators. For the
resulting integer adjacency matrix \(M_n\) we have
\[
        (M_n^{J_n})_{\mathrm{initial},\mathrm{terminal}}
              =\Delta^{2J_n} A_n .
\]

If the original graph has \(e\) edges, the outdegree is at most
\((e+2)^2\) counting multiplicities. Each scaled weight has absolute
value at most \(A^2\) with \(A\) from Section~\ref{sec:rational}.
For the least integer \(b\ge1\) with \((e+2)^2 A^2<2^b\), put
\(r=bJ_n\). The absolute value of the entry is strictly below
\(2^r\). Although \(r\) may be exponentially large, its binary
representation has polynomial length. We can therefore test the
entry using moduli that fit in polynomial space.

\begin{lemma}[Modular zero test]\label{lem:modular}
An integer of absolute value less than \(2^r\), \(r\ge1\), is zero
if and only if it is zero modulo every integer from \(2\) through \(2r\).
\end{lemma}
\begin{proof}
For a prime \(p\) the exponent of \(p\) in the central binomial
coefficient equals
\[
 \sum_{j\ge1}\left(\left\lfloor\frac{2r}{p^j}\right\rfloor
                       -2\left\lfloor\frac{r}{p^j}\right\rfloor\right).
\]
This counts multiples of successive prime powers in the factorials.
Each summand is zero or one and vanishes for \(p^j>2r\).
Thus \(\binom{2r}{r}\) divides \(\lcm(1,\ldots,2r)\).
Also \(\binom{2r}{r}=\prod_{j=1}^r(r+j)/j\ge2^r\).
A nonzero common multiple of the moduli would be too large.
\end{proof}

\begin{proof}[Polynomial space over \(\Q\)]
Lemma~\ref{lem:modular} lets us test the entry one modulus at a time.
For \(j>1\) and \(u=\lfloor j/2\rfloor\), the identity
\[
              (M_n^j)_{ab}=\sum_v (M_n^u)_{av}(M_n^{j-u})_{vb}
\]
gives a recursion of depth \(O(\log J_n)\) for the requested entry.
We enumerate the intermediate vertices \(v\) in their stored
representation, evaluating the two factors successively and
accumulating the sum modulo the chosen
modulus. At exponent one we enumerate individual edges, and at exponent
zero we use the identity matrix. Every vertex, exponent, modulus and
running residue has polynomial bit length, and the scaled edge weights
can be generated in polynomial space. The same holds for the indices
used to enumerate lengths and moduli. Together with the length
estimate of Section~\ref{sec:rational}, Lemma~\ref{lem:modular}
therefore gives a deterministic polynomial-space procedure.
\end{proof}

The same paired graph also explains how to obtain a singly exponential
length bound over the rationals from language counts. We drop the
counts and partial balances from the states, test both balances at
the end and impose one further balance,
\[
             2(C+1)(1+\#\{\text{letter pairs}\})
                         -\#\{\text{steps}\}=0 .
\]
An initial offset supplies the constant. This forces exactly \(J_n\)
steps for \(n\) letters, including the padding, since each balanced
component already satisfies the silent bound. Each signed balance can
be stored as two nonnegative coordinates tested for equality, an
unambiguous linear constraint.

After scaling by \(\Delta^2\) per step, encode each nonzero integer
edge weight \(w\) by a block identifying the edge and a binary integer
in \([0,|w|)\). All blocks have the same length, using a common bit
width. A finite control compares digits with the bound, records the
sign of the product and updates the coordinates once per block.
A separate first symbol supplies the offset. In each sign class a
block string determines the path and every integer choice uniquely.
Thus the positive and negative encodings each give an unambiguous
Parikh automaton of polynomial size and fixed dimension. Their word
counts differ by \(\Delta^{2J_n}A_n\) at the corresponding encoded
length and agree outside this progression. The bounds for the two individual
series and the argument for their difference in~\cite[Proposition~22
and Appendix~H]{bckn} give a singly exponential bound on the first
index at which their counts differ over \(\Q\). The direct residue proof
above is independent of this argument and also supplies the
parameter derivatives needed in Section~\ref{sec:uniform}.

\subsection{Polynomial space in positive characteristic}\label{sec:finite}

In positive characteristic a sum of squares may vanish even when
one of the summands is nonzero. We return to the matrix detector.
After the coordinate reduction it suffices to work over
\(\mathbb F_p\). For each \(0\le n<p^{b-1}\) we test every entry of
\([t^n]F\) one monomial at a time. A monomial has total degree
\(n\) in the \(|\Sigma|D^2\) detector entries. Lemma~\ref{lem:short}
bounds the number of exponents in its description, while
Proposition~\ref{prop:positive} bounds the bit length of \(n\).
Both bounds are polynomial, so we can store the entire exponent
vector.

For entry \((i,j)\), a walk starts at the source with detector
index \(i\), zero balances and all counts zero. A silent edge keeps
the index. On a letter \(a\), the index can change from \(u\) to
any \(v\), incrementing the count of \((G_a)_{uv}\). Each step
retains its graph weight. We enforce the prescribed exponent vector
as upper bounds and the same silent budget \(H_n=C(n+1)\) as before.
The exit to a terminal with a unit loop requires the sink, index
\(j\), zero balances and exact exponents. The exit has weight one.

The initial-to-terminal entry at exponent \(n+H_n+1\) is exactly
the requested coefficient. Each term in a matrix product specifies
the intermediate indices, and each walk has unique terminal padding.
The construction includes the empty word. The same powering recursion
as over \(\Q\), now modulo \(p\), needs polynomial space. The loops
over entries, vectors and lengths also do, without ever expanding a
word or storing the coefficient polynomial. Lemma~\ref{lem:alternating}
and Proposition~\ref{prop:positive} prove correctness.

\subsection{A randomized test for small primes}\label{sec:random}

Throughout this subsection we fix \(c,k\). A random substitution
replaces the enumeration of detector monomials. The section
operators of
Section~\ref{sec:positive} replace the enumeration of lengths.
The running time is polynomial in the input length and the
\emph{value} of \(p\). The algorithm always accepts equal series
and rejects unequal series with probability at least \(1/2\),
giving \(\mathsf{coRP}\) for fixed or unary \(p\).

We first show how to test the specialized series exactly. We then
bound the probability that specialization hides a discrepancy.

\begin{lemma}[Testing a substitution]\label{lem:substitution}
Let the graph weights lie in \(\mathbb F_p\) and let \(K'\) be an
extension of degree \(l\) given by a monic irreducible polynomial.
For specified matrices \(G_a\) over \(K'\), one can test \(F(t)=0\)
in time polynomial in the input length, \(p\) and \(l\).
\end{lemma}
\begin{proof}
All steps use exact polynomial arithmetic over \(K'\). After
substitution there are just \(m+2\) variables \(t,x,y\), counting
the \(m\) balance variables separately. To compute the determinant
and cofactors of \(B\) without division by polynomials, write
\(B=I-L\) and introduce an auxiliary variable \(u\).
On \(I-uL\), Gaussian elimination without row exchanges works
modulo \(u^{\ell+1}\) because each pivot has constant term one.
The determinant has degree at most \(\ell\) in \(u\). Multiplying
the inverse by the determinant gives the adjugate to the same
precision, and its entries have degree at most \(\ell-1\). Thus
the truncations recover the actual polynomials before we set
\(u=1\). At order \(j\) the entries are sums of products of
\(j\) entries of \(L\), by the rules for series addition,
multiplication and inversion of units. Thus the radii are at most
\(j(C+1)\), so even dense arrays have polynomial size.

For each numerator \(U\), we build the span of Section~\ref{sec:positive}
by applying the \(p\) sections to basis vectors and adjoining
independent images. Semilinearity makes this sufficient. The
dimension is at most \(b\), and the intermediate products
\(H Q^{p-1}\) use at most the box enlarged by a factor \(p\) in
each coordinate. Inverse Frobenius is powering by \(p^{l-1}\),
using \(O(l\log p)\) squarings and multiplications. To evaluate
\(\CT_{t,z}(H/Q)\), set \(t=0\) and invert \(Q(0,z)\) through
\(y\)-degree \(C\ell\). Its constant coefficient in \(y\) is one.
At most \(C\ell\) positive-degree factors can contribute, so the
\(x\)-radii of the inverse needed are at most \(C\ell^2\).
The entry vanishes exactly when this functional kills every basis
vector, by the digit calculation. All dimensions are polynomial,
and arithmetic modulo the defining polynomial costs polynomial
time in \(l,\log p\).
\end{proof}

Suppose the discrepancy is nonzero. For the error estimate, before
any sampling we fix a length \(n<p^{b-1}\) and an entry of its matrix coefficient
that is a nonzero polynomial of total degree \(n\) in the detector
entries. Over \(K'\) of degree \(l=b+2\), choosing the entries
independently and uniformly makes this polynomial vanish with
probability at most \(n/p^l<1/8\).

Indeed, a nonzero polynomial of degree \(n\) vanishes on at most
this fraction of the grid, by induction on the number of variables.
For degree \(j\) in the last variable the leading coefficient has
degree at most \(n-j\), and when it survives there are at most
\(j\) bad choices for the last variable. Since
Lemma~\ref{lem:substitution} tests the whole specialized series,
the algorithm need not know the chosen entry or its index. For an exact
uniform draw, false acceptance forces that particular entry to
vanish. No union bound over lengths is needed.

It remains to construct \(K'\) and sample its elements within a
fixed time bound. A uniformly chosen monic polynomial of degree
\(l\) is irreducible with probability at least \(1/(2l)\).
In the field of \(p^l\) elements
at most \(\sum_{i=1}^{\lfloor l/2\rfloor}p^i\le p^l/2\) elements
have smaller degree, since that degree divides \(l\). Each
monic degree-\(l\) irreducible accounts for \(l\) elements. A monic candidate
is reducible precisely when it has a nonconstant gcd with
\(X^{p^i}-X\) for some \(1\le i\le\lfloor l/2\rfloor\), since these
polynomials contain all irreducibles of degree \(i\). Modular powering
suffices. Failure in \(6l\) independent attempts has probability at
most \(e^{-3}\). There are at most
\(T=6l^2+l|\Sigma|D^2\) prime field coordinates to sample for
the attempts and the entries. Each trial draws
\(\lceil\log_2 p\rceil\) bits and discards values at least \(p\).
After \(\lceil\log_2(8T)\rceil\) trials per coordinate the probability
of any sampling failure is at most \(1/8\). We accept on either
kind of failure. Adding the grid bound gives total error at most
\(e^{-3}+1/8+1/8\), which is less than \(1/2\).
For several output coordinates we reject
if any test rejects. One nonzero coordinate suffices for the same
error bound.

\begin{proof}[Completion of the upper bounds in Theorem~\ref{thm:counters}]
For unambiguous machines, unit weights over \(\mathbb F_2\) give
the language indicators \(g_1,g_2\). Equivalence tests \(g_1-g_2\)
and inclusion tests \(g_1(1-g_2)\), with pointwise multiplication.
The intersection machine for \(g_1g_2\) keeps both controls and both
sets of counters. In each gap it lets the first machine take its
silent steps, switches once, then lets the second take its silent
steps. A common letter restarts the gap, and final choices are made
only after the switch. Each pair has exactly one schedule, including
in the last gap. The product has at most \(2c\) counters, with the
same reversal bound in each, and finite success.

For finite automata, Stearns and Hunt~\cite{sh} give deterministic
polynomial-time tests for both problems, first for unambiguous
machines and then for fixed ambiguity. Here the counter construction
also extends to any fixed ambiguity bound \(a\ge1\).
Fix a prime \(p>a\). With unit weights let \(g_i(w)\) count the
accepting paths modulo \(p\). Then
\[
                   g_1(w)\prod_{j=1}^{a}\bigl(j-g_2(w)\bigr)
\]
is nonzero precisely on the first language minus the second.
The first factor detects acceptance by the first machine. Each
possible positive path count of the second machine kills one factor
in the product. If that count is zero, every factor in the product
is nonzero because the prime exceeds the ambiguity bound.
A constant series \(j\) is realized by a state with initial weight
\(j\), final weight one and a unit loop for each letter. Disjoint
sums and the ordered product construction above realize the test
with at most \((a+1)c\) counters and polynomial size for fixed \(a\).
All reversal restrictions can be retained on the component paths.
The small-prime algorithm and the length estimate give inclusion
and its witness bound. Two inclusions give equivalence with the same
one-sided guarantee since one failed inclusion suffices.
\end{proof}

For words in a given bounded expression the possible periods and
their order are specified in advance. We can mark how often each
period repeats and dispense with random substitution.

\begin{corollary}[Bounded expressions]\label{cor:bounded}
For fixed \(c,k,g\) and fixed or unary \(p\), equivalence over
explicit finite fields of characteristic \(p\), restricted to words
in \(u_1^*\cdots u_g^*\), is decidable in deterministic polynomial
time. The nonempty words \(u_i\) are given explicitly. This includes
unary equivalence. The same conclusion holds for language inclusion
with any fixed ambiguity bound.
\end{corollary}
\begin{proof}
After the coordinate reduction we use the path construction of
Lemma~\ref{lem:alternating} in place of the generic matrices. It
has \(g\) cycles, one forward exit per cycle and no literals. Let
\(v_i\) mark one edge of cycle \(i\). With the leading silent
closure and the two endpoints, the coefficient of
\(t^n v_1^{e_1}\cdots v_g^{e_g}\) is exactly
\(f(u_1^{e_1}\cdots u_g^{e_g})\) when the length is \(n\), and
zero otherwise. Zero laps are allowed on every cycle. Each exponent
tuple fixes a unique path, and different tuples give different
marker monomials even when they spell the same word.

Here the matrix size is the number of vertices of the block graph,
one plus the sum of the block lengths. The letter matrices have
degree at most one in the markers,
since the exits have weight one. The determinant and numerator
in~\eqref{eq:entry}, including the endpoint projection, thus have
degree at most \(\ell\) in each marker. We enlarge the box of
Section~\ref{sec:positive} by \([0,\ell]^g\).
Sections now select a digit for \(t\) and for each \(v_i\), and
zero digits for the balances and \(y\). The same support calculation
applies. Padding shorter digit strings by leading zeros allows
every exponent tuple to be read. The final functional takes the
constant term in the markers as well, by setting them to zero.
There are \(p^{g+1}\) sections and the dimension grows by a factor
of \((\ell+1)^g\) at this matrix size. The calculation in
Lemma~\ref{lem:substitution} is therefore polynomial and uses no
random choices. For inclusion the same construction applies to
the difference test above over a fixed prime exceeding the ambiguity.
\end{proof}

A bound on the number of accepting runs of a Parikh automaton
does not by itself bound the number of ways to verify a final
vector. Disjointness puts each accepted vector in a unique
component. Within it, uniqueness of the period multiplicities
leaves exactly one completion for each accepting run.

\begin{corollary}[Parikh automata]\label{cor:parikh}
For fixed dimension and unary vector entries, inclusion and
equivalence of weakly unambiguous Parikh automata with an
unambiguous presentation of the final constraint are in
\(\mathsf{coRP}\). The same holds with any fixed bound on accepting
runs per word.
\end{corollary}
\begin{proof}
We examine the reverse simulation in the proof
of~\cite[Proposition~33]{bckn} to keep track of size and multiplicity.
In the terminology of~\cite[Sections~3.1--3.2]{bckn}, each letter adds a
vector in \(\mathbb N^d\), and acceptance requires a final state and a total
in a given disjoint union of sets \(u+\sum_i\mathbb N v_i\), with
unique multiplicities in each set. Weak unambiguity means at most
one accepting run per word.

The counter machine first accumulates the vector. At a final state
it can silently select a component, subtract \(u\), then subtract
each \(v_i\) repeatedly in a fixed order, finally testing all
counters for zero. Nonnegative
vectors ensure that an exact decomposition permits all subtractions.
Conversely, the terminal zero test forces the decomposition, so
each accepting run has exactly one completion. Each counter reverses
at most once. Private unit steps cost polynomial size with the
given unary entries, including bases and periods. Since the construction
preserves the exact number of accepting runs, Theorem~\ref{thm:counters}
applies to either promise. The presentation of the constraint itself
must still be unambiguous.
\end{proof}

\subsection{Weights with independent parameters}\label{sec:parameters}

Among the finitely many weights of a machine we can choose a
transcendence basis for the field they generate over the prime
field. The remaining weights then lie in a finite extension of a
rational function field. The next result assumes we are given this
presentation. Finding it from an arbitrary effective presentation
is a separate problem.

\begin{corollary}[Rational function fields]\label{cor:parameters}
For fixed \(c,k\), the singly exponential witness and polynomial-space
bounds hold for explicit finite extensions of
\(\Q(X)\) and \(\mathbb F_p(X)\), where \(X\) is an input list of
independent indeterminates. The same small-prime \(\mathsf{coRP}\)
bound holds in positive characteristic. The basis data and weights
are given in coordinates as ratios of sparse polynomials with binary
exponents, with binary integer or prime field coefficients.
\end{corollary}
\begin{proof}
We remove zero choices by inspecting the input coordinates before
the basis reduction of Section~\ref{sec:decision}. Each scalar edge
weight is a sum of polynomially many products of a bounded number
of input ratios. A common denominator \(\Delta\) is obtained by
multiplying the denominators with repetitions, once for each factor
occurrence in these expressions. The polynomials \(\Delta\) and
\(\Delta w_e\) are thus sums of products with polynomially many
terms and factors in this description. Their degrees are at most
\(2^{\operatorname{poly}(N)}\), and in characteristic zero the
logarithms of their nonzero coefficient norms are polynomially
bounded. Both bounds follow by adding the factor degrees and
multiplying the factor norms. These estimates need no expansion.
Keeping a zero matrix entry after the reduction is harmless, since
even before cancellations there are only finitely many index lifts
of each successful path.

In characteristic zero we use for \(A\) in~\eqref{eq:norm} the
computable upper bound on \(\norm{\Delta}+\sum_e\norm{\Delta w_e}\)
obtained by replacing sums and products by sums and products of
norms. We count \(X\) among the coefficient variables.
Proposition~\ref{prop:rational} uses only derivatives in \(t,z\).
Extracting a coefficient in \(X\)
as well as in the detector entries gives the same integer root bound,
with \(H\) still polynomial. At each candidate length the paired
matrix entry \(\Delta^{2J_n}A_n\) is a polynomial in \(X\).
It vanishes precisely when all length-\(n\) discrepancies vanish, since a sum
of squares of rational functions over \(\Q\) is zero only if each
is zero, as one sees by clearing denominators and evaluating on the
integer grid.

Let \(d_X\) be the degree bound obtained by summing input degrees
within products. The entry has degree at most \(2J_n d_X\), so
successive univariate interpolation lets us test it on the full
grid from zero to \(2J_n d_X\) in each variable. The test evaluates
a cleared polynomial. Even at a zero of \(\Delta\) the cleared
edge weights are defined, so every grid point is usable.
The absolute value of the entry on the grid is bounded by
\[
       \left((e+2)^2 A^2(1+2J_n d_X)^{2d_X}\right)^{J_n},
\]
where \(e\) counts graph edges. Its bit length can be exponential,
but a bound on that bit length has polynomially many bits.
The modular test of Section~\ref{sec:space} applies point by point,
using modular powering for the binary exponents.

In positive characteristic put \(L=p^{b-1}\). The detector bound
over \(\mathbb F_p(X)\) already gives a length \(n<L\) if the series
is nonzero. Here we need a valid specialization of the scalar graph.
The basis reduction fixes this graph before sampling. For the error
estimate we fix one output coordinate with nonzero discrepancy.
The original extension need not remain a field upon specialization. For a witness
\(w\) of length \(n<L\) in this coordinate,
\[
             \Delta^{\,1+n+C(n+1)} f(w)
\]
is a nonzero polynomial of degree at most
\(D_X=(1+L+C(L+1))d_X\). The path length bound leaves one extra
factor of \(\Delta\) after all denominators have been cleared.
Thus wherever the polynomial survives, every denominator is nonzero
and the specialized series is nonzero. Conversely a zero series
remains zero at all points with nonzero denominators. We keep the
original graph and budgets throughout. Edges whose weights become
zero may be left in the graph. Any remaining nonzero path still
satisfies the original promises.

A field of size greater than \(8(D_X+1)\) suffices, and its degree
over \(\mathbb F_p\) can be chosen polynomial in \(N\). For the
polynomial-space algorithm we enumerate monic polynomials until we
find an irreducible one. We then enumerate all points and apply
the test of Section~\ref{sec:finite} at each nonsingular point.
Reducing powers of the generator modulo the defining polynomial
gives the power basis and its multiplication table. Both enumerations
and the test use polynomial space.

For small \(p\) we construct the field and sample one point as in
Section~\ref{sec:random}, including all parameter coordinates in
the sampling budget. We accept on failure or at a zero of the
denominator. The probability of a construction or sampling failure
is at most \(e^{-3}+1/8\), and uniform sampling loses the polynomial
above with probability at most \(1/8\). Conditional on a point
where it survives, three independent finite-field tests miss the
fixed nonzero coordinate with probability at most \(1/8\). We
reject if any test rejects. The total error is below \(1/2\),
and equal inputs are always accepted.
\end{proof}

\subsection{When the reversal budget is part of the input}\label{sec:hard}

So far the polynomial-space algorithms have used a fixed reversal
bound. A binary budget can allow exponentially many reversals even
on a unary input. The reduction uses this freedom, and we obtain
matching upper bounds under two separate promises on counter values.

\begin{proposition}[Binary budgets]\label{prop:binary}
With \(k\) supplied in binary, equivalence is \(\mathsf{PSPACE}\)-hard
over every field, even against the zero machine for deterministic
real-time unary machines with two counters and unit weights.
The deterministic real-time unary unit-weight problem with binary
\(k\) is \(\mathsf{PSPACE}\)-complete under either of two additional
promises on all runs. One may supply a binary upper bound on the
values of two counters, or allow a variable number of counters
taking values in \(\{0,1\}\).
\end{proposition}
\begin{proof}
We adapt the simulation in~\cite[Theorem~6]{hr}. Assigning a
distinct prime to each tape cell lets us bound both the number
of reversals and the counter values in binary. Fix a deterministic
decider for the complement of any language in \(\mathsf{PSPACE}\).
On input \(x\) let it use \(s\ge1\) binary tape
cells for a known polynomial \(s=s(|x|)\), with the head position
and control state stored in the finite control of the simulation.
A fixed tape alphabet can be encoded in fixed-size binary blocks.
The computation halts in at most \(B=|Q|s2^s\) moves, where \(Q\)
is its state set, since a repeated configuration would loop.

One counter per cell implements this simulation directly. A forced
initialization writes \(x\) and any boundary symbols in the chosen
encoding. Each subsequent unary letter reads one cell by a zero
test and writes its new bit by a unit update. Only the accepting
halt is final, with no outgoing steps at either halt. Initialization
and \(B\) give a binary reversal budget of polynomial bit length
valid on all paths. The machine is equivalent to zero precisely when
\(x\) belongs to the original language, over any field.
For the matching upper bound under either promise, two deterministic
machines can be followed together until their final outputs differ
or a joint configuration repeats. A missing move or an attempt to
exceed \(k\) reversals leads to a dead state. This is safe even
under a promise on successful paths alone, since no continuation
of an over-budget prefix can accept. Storing the values, directions
and reversal counts, together with any enforced budget, takes
polynomial space. The product of the configuration counts has
polynomial bit length, so a step counter suffices to stop the
simulation.

To carry out the simulation with two counters, we encode the tape
by the product of the primes \(p_i\) at positions holding one.
The second counter serves as scratch space and is zero between moves.
There are \(s\) distinct primes at most \(2r\) for \(r=16s^2\).
Indeed,
the proof of Lemma~\ref{lem:modular} gives
\(2^r\le\lcm(1,\ldots,2r)\le(2r)^{\pi(2r)}\), where
\(\pi\) counts primes, and \(s\log_2(2r)\le r\).
Trial division thus supplies the primes in polynomial time.

To read cell \(i\), the control records the remainder as it drains
the product counter in groups of \(p_i\). Each full group adds one
to the scratch counter. Remainder zero means the old bit was one.
In that case the machine transfers the quotient back unchanged to
write zero, or multiplied by \(p_i\) to write one. Otherwise it
restores the old number from the quotient and remainder, multiplying
by \(p_i\) only if the new bit is one. Multiplication drains one
counter while adding \(p_i\) units to the other per unit drained,
followed by a transfer back if necessary. The scratch counter is
again empty. A forced first increment sets the product to one,
and initialization inserts the required primes by the same
routine. All loops use zero or positivity tests and private control
states, consuming one unary letter per unit step or control move.
The primes and the number of control states are polynomially bounded.

Each counter is at most \((2r)^s\) throughout, since a multiplication
only inserts a missing prime. All loops terminate, and a deterministic
halting simulation with \(S\) states therefore takes at most
\(S((2r)^s+1)^2\) steps. This integer is computable in binary in
polynomial time and bounds reversals even on unsuccessful prefixes.
Supplying \((2r)^s\) as the optional value bound proves hardness
also under the two-counter promise.
\end{proof}

For comparison, in the three-counter reduction
of~\cite[Theorem~4 and Corollary~5]{hr} it is the reversal count
alone that must have polynomial bit length. A nondeterministic
machine running for at most \(T=2^{\operatorname{poly}(|x|)}\)
steps on every branch stores the current tape symbol in the
control of its simulator. Two counters encode the tape on either
side in a fixed base with the nearest symbol least significant
and blank digit zero. With a third counter as scratch space, a push
multiplies by the base and adds a digit, and a pop takes quotient
and remainder. Each operation uses constantly many monotone sweeps
regardless of the values. Initialization and all moves therefore
cost \(O(|x|+T)\) reversals with a fixed effective constant.
Here the input specifies a branch, whereas the two-counter machine
above needs only a unary clock. We give every elementary transition
a distinct name, including the forced steps. The deterministic
simulator reads one name per step and rejects malformed codes.
Each legal branch thus has a word specifying it uniquely.
Equivalence to zero expresses absence of an accepting branch.
The counter values themselves may have exponentially many bits.

The shortest witness can grow exponentially in the number of
phases even when the reversal budget grows only linearly. Starting
with one unit, we alternate the two counters for \(j\) phases,
doubling the contents on each transfer. With a separate constant-size
control for each phase and acceptance only at
the end, the sole accepted unary word has length at least \(2^j\)
with at most \(j\) reversals per counter. Both this example and
Proposition~\ref{prop:binary} use growing budgets. Neither gives
such a lower bound for fixed \(c,k\).

\subsection{The role of a supplied reversal bound}\label{sec:implicit}

The graph construction needs \(k\) before the search for a witness
begins. Can we recover a bound if we know only that one exists?
The answer depends on which runs the promise covers. Howell and
Rosier~\cite[Section~3.3]{hr} discuss unknown bounds and the test
for a violating computation.

Suppose \emph{all} runs from initial configurations have a common
finite reversal bound. For \(j=0,1,\ldots\) we construct a real-time
machine that reads a letter naming each transition, including each
silent one. It uses unit weights, tracks directions and reversal
counts in the control, and halts and accepts just when some counter
first exceeds \(j\) reversals. This prefix checker has supplied bound
\(j+1\). A word has a positive coefficient precisely if some such
prefix spells it. The first \(j\) for which the rational zero test
reports an empty checker is a valid bound. The all-runs promise
guarantees termination, with no complexity estimate for this search.

The promise of an unspecified common bound on successful paths alone
leads to an undecidable problem. Halting is undecidable for deterministic
two-counter programs with increment and zero-or-conditional-decrement
instructions~\cite[Definition~2 and Theorem~6]{dudenhefner}.
A successful decrement jumps to the indicated instruction. A zero
test that finds the counter empty advances to the next instruction,
as does an increment. Execution halts when there is no instruction
at the current index. We install the prescribed initial counter
values from zero by forced increments and start the simulation at
the prescribed index. The machine reads one unary letter at each
step, including initialization, and accepts only at halt, with no
outgoing transitions there. All weights
are one. Determinism gives at most one successful path over
\emph{all} words, so some finite reversal bound on successful paths
always exists. Equivalence with the zero machine would decide
nonhalting. This construction supplies neither a value of \(k\) nor
a guarantee on failed runs.

\section{Visibly pushdown automata on a common alphabet}\label{sec:visible}

For counters we used a bound on the number of changes of direction.
A visible stack may change direction arbitrarily often, but the
input determines the same matching of calls and returns for both
machines. Once the state records the top
symbol, a matched factor acts independently of the stack below it.
We can therefore bound the length needed to span the matrices of
matched factors, then account separately for the unmatched letters.

Both machines use the same partition of \(\Sigma\) into calls,
returns and internal letters. A call pushes one symbol. A return
pops one symbol or, at the empty stack, uses a specified bottom
transition. Internal moves preserve the stack and are the only
moves that may be silent. We retain the assumption of finite success.

The control may inspect the top and the final weight may depend on the
top or on emptiness. We store the current top, including a special bottom
value, in the state. A push then saves the old top on the stack, and a
pop restores it. In this encoding calls and internal moves use the
state alone, and returns use the popped symbol or the bottom rule.
Let \(s\ge1\) be the number of states after this encoding and disjoint
sum, retaining a dummy state if necessary.

A well-matched word preserves the stored top. We therefore group
states by component machine and stored top, including bottom.
For group sizes \(s_i\) write \(d_*=\sum_i s_i^2\).
\begin{theorem}[Visible stacks]\label{thm:visible}
Over any field, inequivalent machines on a common visibly pushdown
alphabet have a distinguishing word of length at most
\[
                        (s-1)2^{d_*-1}.
\]
This includes unmatched calls and returns.
\end{theorem}
\begin{proof}
A silent stretch of length at least \(s\) repeats a state at the same
stack. On a successful path the intervening cycle could be repeated
indefinitely, contrary to finite success. With \(E\) the silent matrix,
right multiplication of the initial row and each letter-action matrix
by \(\sum_{j=0}^{s-1}E^j\) counts each admissible silent stretch once,
including the leading one.

For a well-matched word no return reaches below the starting height,
so the state matrix is independent of the lower stack. The span
argument of~\cite[Section~6]{kmoww} for rational weights carries over
because the two operations on matched words are bilinear and linear.
Let \(C_{a,\gamma}\) and \(R_{b,\gamma}\) be the matrices for pushing
and popping symbol \(\gamma\), including the post-letter closures.
The initial space is spanned by the identity and the internal letter
matrices. Each round retains the space and adjoins the span of its
pairwise products and the images under all maps
\[
              X\longmapsto\sum_\gamma C_{a,\gamma} X R_{b,\gamma}
\]
for a call \(a\) and return \(b\). The products concatenate words
and the displayed maps enclose a word in a matching pair. Thus each
space is spanned by matrices of actual well-matched words. These
operations generate every well-matched word. Moreover a matched
factor leaves the stored top unchanged, so every matrix lies in the
block diagonal space of dimension \(d_*\). Each strict enlargement
raises the dimension by at least one. If the initial dimension is
one, the identity spans the initial space at length zero. Wrapping
a word in a matching pair can still enlarge the space. If the initial
dimension exceeds one, length one suffices initially and at most \(d_*-2\)
enlargements remain.
One round replaces a length budget \(l\) by \(\max(2l,l+2)\).
Starting at zero gives budgets \(2,4,8,\ldots\), and starting at
one gives \(3,6,12,\ldots\). In either case the full span has
generators of length at most \(2^{d_*-1}\).

It remains to account for unmatched letters. Matching each return
to the most recent available call puts every unmatched return before
every surviving call. A word ending at bottom is a concatenation of
matched words and bottom returns. A word ending above bottom has
such a prefix, then its first surviving call, then a concatenation
of matched words and surviving calls. A surviving call contributes
\(\sum_\gamma C_{a,\gamma}\), since its saved symbol is never popped.
The state still records the current top.

We can use one set of generators for the whole word. Include the
short matched matrices, the bottom-return matrices (zero outside
bottom rows), and the surviving-call sums. Every word acts from
the initial row as a product of these matrices or a linear
combination of such products. Conversely a bottom return following
a surviving call gives zero, since matched factors preserve the top
group and every call leaves a nonbottom top. Every product with
nonzero output therefore describes a valid concatenation in the
stated order, with exactly the indicated matching.

We start with the span of the initial row after silent closure.
At each round we adjoin all right products of the current rows by
one generator. For a nonzero output the starting row is nonzero, and
once a round adds no dimension the span is invariant. Thus at most
\(s-1\) factors suffice to span all reachable rows. Some such product
has nonzero final output and each factor costs at most \(2^{d_*-1}\)
letters.
\end{proof}

\section{Linear grammars and unmarked one-turn stacks}\label{sec:linear}

Two one-turn machines can read the same word and turn at different
positions. Without a visible marker, the input need not determine
either position, so we lose the common matching used in the preceding
proof. We describe a one-turn path by a linear derivation and
eliminate the unknown series one at a time.

The elimination method for unambiguous linear grammars in~\cite{linear}
suggests removing a suffix, solving for a pivot and checking the
derivative equation left out by the substitution. To bound the
length of a witness over an arbitrary field, we measure the dimension
of the space spanned by residuals. Even a one-state representation
can have infinitely many distinct residuals over an infinite field.
The saving comes from treating the coefficients of a derivative
equation together. Every occurrence of the inverse pivot after
substitution uses the same space of quotients.

\begin{theorem}[Linear grammars and one turn]\label{thm:linear}
Over any field consider two weighted linear grammars with finite
success, normalized together to \(r\) variables as in
Section~\ref{sec:grammar}. Let \(F_0=0,\ F_1=1\) and
\(F_{j+2}=F_{j+1}+F_j\). Unequal series have a witness of length
at most
\[
                         r F_{2r+1}.
\]
The same conclusion holds for one-turn pushdown automata with finite
success, allowing silent pushes, pops and stays. For \(s\) states
after the normalization of Section~\ref{sec:stack}, one may take
\(r=2s^2\). The bounds are \(2^{O(r)}\) and give decision procedures
over effective fields.
\end{theorem}

\subsection{Ranks of coefficient series}

We need two properties of this dimension. It must bound the length
of a word witnessing a nonzero coefficient series, and it must
remain under control when we solve for a pivot and substitute it
in the other equations.

The concatenation product of word series is
\((UV)(w)=\sum_{xy=w}U(x)V(y)\), with unit \(1\)
supported at \(\eps\). For a letter \(a\) and word \(v\) put
\[
              (D_a X)(w)=X(aw),\qquad (R_v X)(w)=X(wv).
\]
For a word \(u\), the left quotient satisfies \((D_u X)(w)=X(uw)\).
For a matrix \(B\) of word series, write \(\mathcal V(B)\) for the
span of the \emph{nonempty} left quotients of its rows, with the
quotient taken componentwise. Put \(\nu(B)=\dim_{\F}\mathcal V(B)\).
We treat each row as a single vector of series. In particular,
all entries of a scalar column share one space. Constant matrices
have \(\nu=0\). The following three facts will be useful.

\begin{enumerate}
\item If an entry of \(B\) is nonzero, it is nonzero on some word of
length at most \(\nu(B)\). For that entry, all left quotients
including the empty one span dimension at most \(1+\nu(B)\), by
projection onto its column. The spans reached through successive
lengths start at dimension one and grow until invariant. Evaluation
at \(\eps\) detects a nonzero quotient by then.
\item Right quotients commute with left quotients, so
\(\nu(R_v B)\le\nu(B)\). Removing columns also cannot increase this
dimension.
\item For compatible matrices the product rule is
\[
             D_a(BC)=(D_a B)C+B(\eps)D_a C .
\]
It implies
\(\mathcal V(BC)\subseteq\mathcal V(B)C+\mathcal V(C)\).
The right side contains the first derivatives of all rows and is
invariant under further left quotients.
\end{enumerate}

For a scalar series \(q\) with \(q(\eps)\ne0\), the geometric expansion
after extracting the constant gives a two-sided inverse. The equation
\(h q=c\) then gives
\[
             D_a h=(D_a c-h(\eps)D_a q)q^{-1}.
\]
In particular if \(q\) is one entry of a column \(Q\), then
\(\mathcal V(Q q^{-1})\subseteq\mathcal V(Q)q^{-1}\).
Indeed, the displayed identity puts all the first derivatives in
this space, and applying it again with \(c\in\mathcal V(Q)\) proves
invariance. The bound for the whole column is independent of the
number of rows.

\subsection{Eliminating a variable in an affine derivative system}

Let \(X=(X_1,\ldots,X_r)\) be a row of unknown series with specified
empty values and equations
\[
             D_a X_j=T_{aj}(X),\qquad
             T_{aj}(X)= b_{aj}+\sum_i X_i A_{aij}.
\]
The coefficients \(b_{aj},A_{aij}\) are fixed series. The equations
determine \(X\) uniquely by length, since the right side at length
\(l\) uses only coefficients of the unknowns through length \(l\).
We want to decide whether each of a finite list of scalar tests
\(d+\sum_i X_i c_i\) vanishes identically. We keep separate bounds
for the coefficients of the equations and those of the tests.
Write \(B_a\) for the \((r+1)\times r\) matrix whose row zero is
\((b_{aj})_j\) and whose row \(i\ge1\) is \((A_{aij})_j\).
Each test has a column \((d,c_1,\ldots,c_r)^{\mathsf T}\).
Suppose \(\nu(B_a)\le A\) for each \(a\) and the dimension of each
test column is at most \(B\), where both bounds are nonnegative
integers. Define
\begin{equation}\label{eq:recursion}
 \begin{aligned}
 K(0,A,B)&=B+1,\\
 K(r,A,B)&=B+1+K(r-1,A+B,A+2B)\qquad(r\ge1).
 \end{aligned}
\end{equation}

\begin{lemma}[Elimination]\label{lem:pivot}
If every test vanishes at all lengths strictly below \(K(r,A,B)\),
then every test vanishes identically.
\end{lemma}
\begin{proof}
The induction on \(r\) uses a short suffix to obtain an invertible
coefficient. If all linear parts are zero, the dimension bound on each
test column suffices. This includes \(r=0\). Otherwise, in a test
with nonzero linear part, let \(v\) be a shortest word for which
some \(c_i(v)\ne0\). We have \(|v|\le B\). The right
quotient of the test by \(v\) is
\[
 Q(X)=e+\sum_i X_i q_i,\qquad e=R_v d,\qquad q_i=R_v c_i .
\]
In fact, in a product evaluated at \(wv\), any cut beyond the end of
\(w\) leaves fewer than \(|v|\) letters for \(c_i\), and so contributes
zero. For some \(p\) we have \(q_p(\eps)\ne0\), so \(q_p\) is
invertible. The equation \(Q=0\) specifies the pivot
\[
              X_p=H(Y)=-\left(e+\sum_{i\ne p}Y_i q_i\right)q_p^{-1}
\]
in terms of the remaining coordinates \(Y\). Write \(Z(Y)\) for the
row obtained by inserting \(H(Y)\) at \(p\). The column
\(q=(e,q_1,\ldots,q_r)^{\mathsf T}\) satisfies \(\nu(q)\le B\).

So far we know \(Q(X)=0\) only through a finite length.
We must check that imposing it exactly is consistent with the
derivative equation for the discarded variable. Let \(Y\) solve the
smaller system \(D_aY_j=T_{aj}(Z(Y))\) for \(j\ne p\) with the old
empty values off \(p\). Write \(Z=Z(Y)\) for the reconstruction and
\(z=Z(\eps)\). We retain all the original tests evaluated at \(Z\)
and include for each letter \(a\) the additional test
\begin{equation}\label{eq:guard}
              D_a e+\sum_j z_jD_a q_j+\sum_j T_{aj}(Z)q_j .
\end{equation}
This expression comes from \(D_a Q(Z)\) by replacing every
\(D_a Z_j\) with \(T_{aj}(Z)\), even for the pivot \(p\).

We track the two dimensions separately. Since the rows share the
same inverse, we can bound the change for a whole matrix at once.
Substitution transforms a coefficient matrix or test column \(U\)
into \(\widehat U\) with rows
\[
     \widehat U_i=U_i-(q_i q_p^{-1})U_p\qquad(i\ne p),
     \qquad q_0=e .
\]
The product rule and the inverse estimate give
\[
  \mathcal V(\widehat U)
     \subseteq\mathcal V(U)+\mathcal V(q)q_p^{-1}U_p .
\]
Thus \(\nu(\widehat B_a)\le A+B\), even when we keep the pivot
\emph{column} for the test~\eqref{eq:guard}. Deleting it gives the
smaller derivative system. Each substituted old test has dimension
at most \(2B\). The new test column is the product of
\(\widehat B_a\) and \((q_1,\ldots,q_r)^{\mathsf T}\), with
\(D_a e+\sum_j z_j D_a q_j\) added to row zero. Its space lies in
\[
  \mathcal V(\widehat B_a)(q_1,\ldots,q_r)^{\mathsf T}
        +\mathcal V(q),
\]
since the term added already belongs to the second summand.
This bounds the new test dimension by \(A+2B\). Estimating the
summands of~\eqref{eq:guard} separately would lose a factor of order
\(r\) at every elimination.

Let \(k'=K(r-1,A+B,A+2B)\). The suffix costs at most the test
dimension. The extra letter in the recurrence pays for differentiating
the reconstructed identity. More precisely, vanishing below
\(B+1+k'\) and \(|v|\le B\) imply that \(Q(X)\) vanishes through
length \(k'\), including the endpoint. Hence \(X_p\) agrees through \(k'\)
with \(H\) applied to
the other coordinates of \(X\), since multiplying by \(q_p^{-1}\)
cannot lower the order. The smaller solution agrees with those
other coordinates through \(k'\) as well. Indeed they start with
the same empty values. Agreement through \(l<k'\) implies agreement
of the reconstructed row through \(l\) by the pivot estimate and the
product formula. The derivative equations then give agreement of all
nonpivot coordinates through \(l+1\). Thus \(Z\) and \(X\) agree
through \(k'\), including their empty values.

The substituted tests now vanish below \(k'\). Taking one derivative
of \(Q(X)\) uses one letter, so \(D_a Q(X)\) vanishes strictly below
\(k'\). In that range agreement of the rows and the original derivative
equations identify the additional tests with this derivative. Induction
makes every reduced test zero. Since \(Q(Z)=0\) by construction, subtracting
\eqref{eq:guard} from \(D_a Q(Z)\) leaves precisely
\[
                      \bigl(D_a Z_p-T_{ap}(Z)\bigr)q_p=0.
\]
Right multiplication by \(q_p^{-1}\) recovers the missing equation.
The empty values agree, so uniqueness gives \(Z=X\). The original
tests vanish identically.
\end{proof}

\subsection{Weighted linear grammars}\label{sec:grammar}

A linear grammar has at most one variable on each right-hand side.
Its rules have field weights, and the value of a word is the sum
over successful derivations of the products of their rule weights.
We assume finite success before cancellation. After renaming the
variables of the two grammars apart, we take the difference of their
start series as the output.

There is one obstacle to applying Lemma~\ref{lem:pivot}. A derivation
can emit arbitrarily many letters on the right before it emits the
first letter on the left. To obtain the left derivative equations
we must sum the effects of all such sequences of right emissions.

We first discard zero-weight rules and trim to variables and rules
occurring in successful derivations. A start with empty language
may be kept with no rules. A cycle of useful unit rules \(A\to B\)
would give infinitely many derivations of a single word. Hence
the useful unit graph is acyclic.

We split long rules before summing unit paths. In a production
\[
              A\longrightarrow a_1\cdots a_l B b_1\cdots b_j
\]
a chain of private variables emits the left letters in order.
It then appends the right letters in the order \(b_j,\ldots,b_1\),
ending at \(B\). Each right step places its letter just inside the
suffix already produced. A step emitting on the left may also append
one right letter. For a terminal string the chain emits from the
left and ends with an empty production. One step carries the
original weight and the others have weight one.

For each variable \(A\) and each nonunit rule \(B\to\alpha\) of
weight \(w\), the new rule \(A\to\alpha\) has weight \(w\) times
the sum of the weights of unit paths from \(A\) to \(B\). This
includes the empty path when \(A=B\). Reverse topological order
suffices to compute the sums. Each derivation has a unique partition
into unit paths followed by nonunit rules, so contraction preserves
the weighted sum. The numbers of rules and variables stay polynomial
in the original size.

With \(r\) variables the normalized system in row notation is
\[
               X=b+XR+\sum_{a\in\Sigma} a X T_a .
\]
Here \(b\) is a row of scalars, entries of \(R\) are linear
combinations of letters with no empty term, and entries of \(T_a\)
are supported on \(\eps\) and single letters. The displayed \(a\)
acts by left concatenation on each component. Let
\(S=(I-R)^{-1}=\sum_{j\ge0}R^j\). Right multiplication by \(S\)
after moving \(XR\) to the left gives
\[
       X(\eps)=b,\qquad D_a X=D_a(bS)+X(T_aS).
\]
For the scalar coefficient matrix \(R_a=[a]R\) one has
\(D_a S=R_a S\). The rows of \(S\) thus span an invariant space
of dimension at most \(r\). All nonempty left quotients of the rows
of \(T_a S\) belong to this space by the product rule and the support
of \(T_a\). The row \(D_a(bS)\) already lies in it. Hence \(A=r\)
suffices, while the scalar output weights give \(B=0\).

Starting from \((r,0)\), the update \((A,B)\mapsto(A+B,A+2B)\)
in~\eqref{eq:recursion} gives
\((rF_{2j-1},rF_{2j})\) after \(j\ge1\) steps. Consequently
\[
       K(r,r,0)=\sum_{j=0}^r (1+rF_{2j})
               =1+rF_{2r+1},
\]
where the sum telescopes by the Fibonacci recurrence.
Lemma~\ref{lem:pivot} proves the bound. Each word coefficient is
computable by length from the normalized equations.

\subsection{A one-turn path as a linear derivation}\label{sec:stack}

Along a one-turn path the stack height is first nondecreasing and
then nonincreasing. Either part may be empty. Pushes and pops
change the height by one, and every step may read a letter or be
silent. The grammar will be linear because no push can follow the
first pop.

We store the top in the control as in Section~\ref{sec:visible}.
To allow a final weight at any permitted top or empty status, we add
a private mode that drains the stack. A silent entry carries the old
final weight, followed by forced silent unit-weight pops until empty.
Only the empty drain accepts. Every old successful path has a unique
completion, which preserves the turn bound. Let \(s\) count the
states after these changes and the disjoint sum.

Let \(I_0,U_\gamma,D_\gamma\) be the matrices of stays, pushes of
\(\gamma\) and pops of \(\gamma\), respectively. We keep their
elementary summands as distinct weighted letters or empty labels.
Two \(s\times s\) matrices of variables suffice. Initially the equations
below specify productions, so no sum over paths between arbitrary
states is required.
\[
       X=I+I_0 X+Y,\qquad
       Y=Y I_0+\sum_\gamma U_\gamma X D_\gamma .
\]
An \(X\)-path joins the given states at the same stack height in
one turn or less, never passing below that height. It is empty, starts
with a stay followed by an \(X\)-path, or begins with a push. The last
case is represented by \(Y\). Removing trailing stays from a \(Y\)-path
exposes its last pop, which must match the initial push. A return to
the starting height followed by a further push would require a second
turn. The interior is again an \(X\)-path.
Conversely every expansion describes such a path, with the matching
symbol enforced by \(\gamma\). The decomposition is unique at the
level of steps, even if some or all labels are empty.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:linear}]
The weighted sum of the initial-to-drain entries of \(X\) at bottom,
with the appropriate initial weights, is the discrepancy series.
The productions select exactly the one-turn paths, which also suffices
if the turn bound is promised only on successful paths. We trim
from the bottom-to-drain output entries, retaining only productions
that occur in a successful derivation. This precedes any combination
of alternatives whose weights could cancel. The terminal lengths
already have the required form, so contraction of unit rules leaves
at most \(2s^2\) variables.
Padding with zero variables if necessary gives \(r=2s^2\).
The grammar result applies, and the growth of~\eqref{eq:recursion}
with a polynomial number of variables is singly exponential.
On unambiguous inputs, unit weights give language equivalence
in both stack models.
\end{proof}

\subsection{A limitation of the rank argument}

The linearity assumption enters when we bound the ranks of the
coefficients. A branching production may require a product of two
independently recursive series \(X Y\). Removing a left letter
from \(X\) leaves \(Y\) among the right coefficients, and even a
one-turn series \(Y\) can have infinite rank. For the characteristic
series of \(\{0^j1^j:j\ge0\}\), evaluating the left quotients by
\(0^i\) on the words \(1^k\) gives the infinite identity matrix.

Thus the first elimination may already require a coefficient outside
the finite-dimensional spaces used here. Counting the initial
recursive factors also gives no bound after inversion. A geometric
inverse can contain arbitrarily high powers of a single series
with zero constant term. The quantitative argument stops at one turn.
For a different approach to bounded height reversals see~\cite{pwstack}.

\section{Finite verification}\label{sec:checks}

A path counted twice can be hard to detect after cancellation.
The counter and stack constructions preserve multiplicities before
cancellation, so on finite examples we can compare two independent
counts. The accompanying program \texttt{verify.py} makes these
comparisons over the integers, the rationals and finite fields.

For example, on a graph with two balances the program computes the
same coefficients in two ways. It counts distributions of silent
increments among gaps and independently multiplies Laurent
polynomials. It compares the sums of squares with the entries of
the synchronized path construction, including reductions modulo
\(12\), \(101\) and \(143\), and checks a noncommuting two-dimensional
substitution in~\eqref{eq:entry}.

Other examples cover flag and transfer histories, coefficient rows,
alternation, factor graphs, sections, residue identities, commuting
derivatives and both deformation calculations. For stacks the program
compares direct paths with visible summaries, tests the pivot identities
in several characteristics and counts one-turn decompositions before
erasing silent labels.

The numerical checks use some looser estimates. On two-by-two
matrix units the program alternates five factors, one more than the
identity in Lemma~\ref{lem:short} requires at that size. The
program also uses a coarser count based on subsets of factors.
The visible-stack example compares paths and summaries through length six and uses
\(2l+2\) as a length estimate. The elimination examples check
truncated series identities and a factorial estimate. They do not
verify the Fibonacci bound. The general dimension bounds, the
randomized algorithm and the reductions rely on the proofs above.

\appendix
\section{Word contexts modulo a common suffix space}\label{app:contexts}

In Section~\ref{sec:detectors} we found periodic pieces of a witness
by studying matrices over a commutative ring. Could we find the same
kind of decomposition by counting independent word contexts over
the ground field \(\F\) alone? For one unrestricted counter we can
account for the effect of zero tests by taking all rows modulo a
common space of suffix functions. With two counters, even one
reversal per counter suffices to defeat this argument.

For any word series \(f\), let
\[
 M_v(x,y)=f(xvy)\qquad(x,y\in\Sigma^*).
\]
For \(U\subseteq\F^{\Sigma^*}\) a subspace of suffix functions,
denote the family of rows of \(M_v\), each taken modulo \(U\), by
\([M_v]_U\). A linear combination of these families vanishes exactly
when every row of the combined matrix belongs to the same \(U\). Put
\[
       d_L(f;U)=\dim_{\F}\Span\{[M_v]_U: |v|\le L\}.
\]

\subsection{A criterion for short periods}

A dependence modulo the suffix space lets us replace a factor by a
linear combination of earlier words up to an error in that space.
For the first witness, the dimension of this common space will
bound the number of occurrences of factors that require such a
replacement.

\begin{lemma}[Common suffix space]\label{lem:context}
Let \(L\ge1\), \(\dim U\le H\) and \(d_L(f;U)<L(L+1)/2\).
For \(f\ne0\), order words first by length and then lexicographically.
The first witness has the form
\[
             v_0 u_1^{e_1} v_1\cdots u_s^{e_s}v_s ,
 \qquad e_i\ge1,\qquad 1\le |u_i|\le L ,
\]
where \(J=(H+1)L\), \(\sum_i|u_i|\le J\) and
\(\sum_i|v_i|\le3J\). The \(v_i\) may be empty, and \(s=0\)
is allowed.
\end{lemma}
\begin{proof}
The dimension bound gives a short list of allowed factors, and
minimality of the witness limits how often it can depart from the
list. We scan all words through length \(L\) in the stated order,
retaining a word if its family adds a dimension. For some \(1\le l\le L\)
there are at most \(l\) retained words of length \(l\), by the
dimension hypothesis. Call these length-\(l\) words allowed. For a
disallowed \(v\) of that length there is a relation
\[
                E_v=M_v-\sum_{a\prec v}c_{v,a}M_a
\]
with every row of \(E_v\) in \(U\). The earlier words \(a\) may
be shorter than \(v\).

In the first witness \(w\) list all occurrences of disallowed
length-\(l\) factors, in increasing order of start, as
\(w=x_i v_i y_i\). Overlaps are allowed. Evaluating the rows
\(E_{v_i}(x_i,\cdot)\) on the columns \(y_j\) gives a square
matrix with diagonal entries \(f(w)\), since replacing \(v_i\) by an earlier
word gives an earlier word in this context. For \(j>i\) the
suffix \(y_j\) is shorter than \(y_i\), even for overlapping
occurrences. Thus \(x_i v_i y_j\) is shorter than \(w\) and the
entry is zero. The matrix is triangular and nonsingular. Its rows come from \(U\),
so there are at most \(H\) occurrences.

We now set aside the leftmost disallowed factor as \(l\) fixed
letters in its original position and repeat on the suffix following
it. Each of at most \(H+1\) intervening pieces contains
only allowed length-\(l\) factors. Lemma~\ref{lem:factors} gives total
period length at most \((H+1)l\), with every period of length at most
\(l\). Including the removed blocks, the literal length is at most
\((3H+2)l\). These imply the stated bounds.
\end{proof}

\subsection{One unrestricted counter}

Far from zero, a single counter behaves like an unrestricted integer
balance. We separate this behavior from the correction at zero in the
one-way model of Section~\ref{sec:intro}, now without a reversal
restriction. Here \(p\ge1\) counts the states in the disjoint sum.

\begin{lemma}[One-counter quotient]\label{lem:quotient}
Set \(b=1\) in real time and \(b=p\) when silent steps are allowed.
For every \(L\ge1\) there exists a suffix space \(U\) such that
\[
         \dim U\le p(2bL+1),\qquad
         d_L(f;U)\le p^2(2bL+1).
\]
In particular for \(L=4bp^2\) the hypothesis of
Lemma~\ref{lem:context} holds with \(H=p(2bL+1)\).
\end{lemma}
\begin{proof}
In real time a block of length \(L\) can reach zero only from
heights at most \(L\). The distribution after a prefix is a row
\(P(z)=\sum_{j\ge0}P_j z^j\), with the exponent denoting height.
Let \(A_a(z)\) be the transition matrix for a positive counter and
\(Z_a(z)\) the matrix for a zero counter, marking a displacement \(e\)
by \(z^e\). With \(B_a=Z_a-A_a\), a step acts by
\[
                        P\longmapsto PA_a+P_0B_a .
\]
The correction cancels any negative height. On a block \(v\) of
length at most \(L\) the result is \(PA_v+R_v(P)\), with \(A_v\)
the ordered product and \(R_v(P)\) supported in \([-L,L]\) in \(z\).
Indeed each update multiplies the preceding error by \(A_a\) and
adds a new correction. The symbols \(A_v\) span dimension at most
\(p^2(2L+1)\). A relation among them leaves, for any prefix, an
actual combination of post-block rows supported at heights zero
through \(L\). Continuing from this finite set of states and heights
on all suffixes gives a common space of dimension at most \(p(L+1)\).
All symbol relations hold modulo this space, proving the real-time
bounds.

Silent steps change the argument because an arbitrarily long
descent may follow a single letter. To recover a finite range of
exponents we mark each silent edge by \(t\) and clear a common
denominator. For a complete word \(w\), finite success makes
\(f_t(w)\) a polynomial with \(f_1(w)=f(w)\). An intermediate
distribution can have infinitely many terms in \(t\), although
only finitely many heights occur at any fixed silent count. We
never specialize these distributions at \(t=1\).

We sum the leading silent stretch and group each subsequent letter
with its following silent stretch. If \(P\) precedes such a letter and
\(Q\) follows its stretch, separating the last silent move gives
\[
          Q=PA_a+P_0B_a+t(QA_\eps+Q_0 B_\eps).
\]
Put \(D=\det(I-tA_\eps)\), \(C=\adj(I-tA_\eps)\) and \(G_a=A_aC\).
It follows that
\[
              DQ=P G_a+(P_0 B_a+t Q_0 B_\eps)C .
\]
The \(z\)-exponents in \(D,G_a\) and the correction are in
\([-p,p]\) by expansion of determinants and cofactors. Also
\(D|_{t=0}=1\). For a block \(v=v_1\cdots v_j\) with \(j\le L\),
the resulting row \(Q_v\) satisfies
\[
        D^L Q_v=P S_v+R_v(P),\qquad
        S_v=D^{L-j}G_{v_1}\cdots G_{v_j}.
\]
Both \(S_v\) and the error have \(z\)-support in \([-pL,pL]\).
For the induction first use \(D^j\). The next letter multiplies the
old error by \(G_a\) and adds \(D^j\) times the new correction.
Finally pad by \(D^{L-j}\) to obtain the same multiplier for every
block length.

We must choose relations that remain independent when we set
\(t=1\). For each \(v\), the coefficients of \(S_v\) form a column
indexed by a pair of states and a \(z\)-exponent. The rank \(r\)
of these columns over \(\F(t)\) is at most \(p^2(2pL+1)\).
Among the nonzero minors of order \(r\) we choose one of least
vanishing order at \(t=1\). Using the selected rows, we express
each nonpivot column in terms of the selected columns. The
coefficients are regular at one by Cramer's rule, since each
nonzero numerator is another such minor up to sign. The relations
hold in all rows by rank.
Denote them by \(c_j(t)\), normalized to have the identity
matrix on nonpivot coordinates. They stay independent at one. If
the rank is zero, the coordinate vectors give the relations.

For every prefix \(x\) and relation \(j\) form the suffix row
\[
        W_{x,j}(t;y)=\sum_{|v|\le L} c_{j,v}(t) f_t(xvy).
\]
All these rows together have rank at most \(H=p(2pL+1)\) over
\(\F((t))\). Indeed, we use the post-prefix distribution for \(P\).
After multiplication by \(D^L\) each combined post-block row is
supported in \([-pL,pL]\) by the symbol relation. This multiplication
is injective because \(D\) is a unit in the series ring in \(t\)
with Laurent polynomial coefficients in \(z\). Rational functions
of \(t\) expanded at zero may have a finite pole, which does not affect
injectivity. The unmultiplied combined rows therefore span dimension
at most \(H\). Continuing on suffixes and applying final weights is
linear there, even for acceptance at arbitrary heights, since every
coefficient of \(t\) has finite height support.

We now specialize the minors of the completed suffix rows.
The intermediate height distributions remain formal throughout.
Every entry of \(W_{x,j}\) is rational in \(t\) and regular at one.
All minors of order \(H+1\) vanish over \(\F((t))\), hence as rational
functions and after specialization. Any finite independent family of
functions admits equally many evaluation points witnessing independence,
by taking a basis among the evaluation columns. Thus the span \(U\)
of the specialized rows has dimension at most \(H\), even with
infinitely many prefixes and suffixes. The independent \(c_j(1)\)
annihilate the families modulo \(U\), giving \(d_L(f;U)\le r\).
Finally for the indicated \(L\),
\[
                L(L+1)/2-p^2(2bL+1)=L/2-p^2>0 .
\]
This proves the threshold assertion.
\end{proof}

\subsection{\texorpdfstring{T\kern0.04em w}{Tw}o counters and ordered stack contents}\label{sec:limits}

The triangular argument of Lemma~\ref{lem:context} needs a single
finite-dimensional space for all prefixes. A second counter makes it
possible to turn each pair of middle-word counts into a different
forced suffix. Consider the characteristic series of
\[
 \bigl\{v\#0^{|v|_0}1^{|v|_1}:v\in\{0,1\}^*\bigr\},
\]
where \(|v|_a\) counts occurrences of \(a\). A deterministic machine
counts the two letters up to the marker and discharges the counters
in order, using at most one reversal in each. For \(i+j\le L\)
use the middle word \(u=0^i1^j\). For each \(r\ge0\) choose the
prefix \(x_r=0^{r(L+1)}\). Restricted to suffixes beginning with
the marker, the corresponding row is a point mass at
\[
                         \#0^{r(L+1)+i}1^j .
\]
These positions distinguish all triples \((r,i,j)\). Every nontrivial
linear combination of the families therefore has infinitely many
nonzero rows of disjoint support after restriction. Such rows cannot
all lie in the restriction of a finite-dimensional \(U\). Thus
\[
             d_L(f;U)\ge (L+1)(L+2)/2
\]
for every such \(U\). Enlarging the common suffix space by any finite
amount cannot restore the threshold.

Remembering order makes the obstruction exponential. A deterministic
one-turn stack accepts the marked palindromes
\(\{v\#v^{\rev}:v\in\{0,1\}^*\}\), where \(v^{\rev}\) reverses
\(v\). With the same prefixes \(x_r\) and all binary middle words
\(u\) of length at most \(L\), the forced suffix starting with the
marker is now
\[
                          \#u^{\rev}0^{r(L+1)} .
\]
Its length determines \(r\) and \(|u|\), after which its initial
letters determine \(u\). The point-mass argument gives
\(d_L(f;U)\ge 2^{L+1}-1\) over every field.

The marked palindromes also rule out the representation
in~\eqref{eq:word} by fixed-size matrix products over a commutative
coefficient ring followed by a linear functional depending only
on total length. For a proposed size \(P\ge1\), consider \(2P\)
distinct binary blocks of a common positive length. Concatenate
them in a fixed order and append the marker followed by the reverse
of that concatenation. Now permute only the blocks before the marker.
In the alternating sum, precisely the identity contributes, with
value one even in characteristic two. All lengths agree, so the
alternating identity proved in Lemma~\ref{lem:short} forces the
same sum to be zero.
Theorem~\ref{thm:linear} obtains a length bound by a different
argument.

\section{Order on independent quadratic branches}\label{app:quadratic}

Lemma~\ref{lem:curve} bounds the order on a single implicit curve
by a product of degrees. For several independent quadratic branches,
an estimate on each monomial separately would not tell us how far
cancellation can raise the order of their sum. We choose a basis
with distinct orders on each branch. Independence of the parameters
then keeps the leading monomials of distinct basis products apart.

\begin{lemma}[Quadratic branches]\label{lem:quadratic}
Let \(z\) be a commuting variable and \(y\) the zero-constant solution
in \(h\ge1\) coordinates of
\[
                          y=bz+B(y,y)
\]
over any field, with \(b\) a constant vector and \(B\) bilinear.
If \(P\) has degree at most \(m\ge1\) and \(P(y)\ne0\), then
\(\ord_z P(y)\le 2^{h-1}m\).
On several such branches with independent parameters and \(h\)
coordinates each, a polynomial of total degree at most \(M\) in
the branch coordinates alone, with nonzero evaluation, has order
at most \(2^{h-1}M\) in total degree.
\end{lemma}
\begin{proof}
The coefficients of \(y\) are determined successively by degree.
Suppose \(s=\ord_z P(y)>0\). Then \(b\ne0\), since \(b=0\)
would force \(y=0\). An invertible linear change of coordinates
gives \(b=(1,0,\ldots,0)^{\mathsf T}\). The first coordinate
satisfies \(y_1=z+O(z^2)\) and hence is a formal parameter \(w\).
The first equation eliminates \(z\). The remaining equations are
\(Y_i-B_i(Y,Y)=0\) for \(2\le i\le h\), and the Jacobian in
\(Y_2,\ldots,Y_h\) at the origin is the identity. The change of
parameter preserves order. Lemma~\ref{lem:curve} with first
polynomial \(P\) and degrees \(m,2,\ldots,2\) gives the assertion.

For each branch, take the nested spaces of evaluations of polynomials
of degree at most \(j\), starting with constants. A basis at
level \(j-1\) with distinct orders extends to one at level \(j\).
Cancelling a leading term of a previously used order raises the
order, so each order on the finite list occurs at most once during
the reduction. We retain each nonzero remainder. A basis
element first added at level \(j\) has order at most \(2^{h-1}j\)
by the first assertion. Products of basis elements whose levels sum
to at most \(M\) span the evaluations in question, by expanding
monomials one branch at a time. Distinct products have distinct
leading exponent vectors because the branch variables are independent.
Among the products with nonzero coefficients, those of smallest total
leading degree therefore retain their leading monomials in the sum.
This proves the bound.
\end{proof}

The factor \(2^{h-1}\) is sharp. On the branch \(y_1=z\) and
\(y_i=y_{i-1}^2\) for \(2\le i\le h\), the monomial \(y_h^m\)
has order exactly \(2^{h-1}m\).

\section*{Formalization}
{\emergencystretch=3em
The accompanying Lean~4 library formalizes
the twenty-seven numbered results of this manuscript
(Theorems~\ref{thm:counters}, \ref{thm:visible}, and~\ref{thm:linear},
Propositions~\ref{prop:positive}, \ref{prop:rational},
\ref{prop:uniform}, and~\ref{prop:binary},
Corollaries~\ref{cor:bounded}, \ref{cor:parikh},
and~\ref{cor:parameters}, and the seventeen lemmas).
The combined statements \texttt{Weighted.BitModel.counters}
and \texttt{Weighted.BitModel.parameters} give
Theorem~\ref{thm:counters} and Corollary~\ref{cor:parameters},
respectively. For Corollary~\ref{cor:bounded},
\texttt{BlockInput.equivalence} and \texttt{BlockInput.inclusion}
accept any listed finite-field basis over \(\F_p\) and its
multiplication table via \texttt{Scalars}. The inclusion test uses
a prime larger than the fixed ambiguity bound.

The proofs of the complexity bounds in Theorem~\ref{thm:counters}
and Corollary~\ref{cor:parameters} use explicit first-order bit-time
and stack-space cost models. A universal Turing-machine simulation
of these instruction sets lies outside the formalization. For fixed
or unary characteristic \(p\), unary and binary representations of
the residues in polynomials over \(\F_p\) are polynomially equivalent.
For Corollary~\ref{cor:parameters}, the formal algorithm samples
the parameters and detector entries together. The argument here
specializes the parameters first and repeats the detector test at
the chosen point.

The comparison in Theorem~\ref{thm:linear} starts with jointly
normalized weighted linear grammars or normalized unmarked one-turn
pushdown automata. The preliminary normalization to the shared
format is external to that comparison.

The proofs use only \texttt{propext}, \texttt{Classical.choice}, and
\texttt{Quot.sound}. The archive records independent checks by
\texttt{leanchecker} and \nolinkurl{nanoda_bin}. The finite examples
in Section~\ref{sec:checks} are checked separately by
\texttt{verify.py}.
\par}

\section*{Acknowledgments}
Qian Peng and Peiwei Wu conceived the research program, shaped the theoretical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}